\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{hyperref}
\usepackage{xcolor}

\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}

\newcommand{\E}{\mathbb{E}}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\dist}{dist}

\title{A certified decrement below the ion-sphere value\\
for the uniform electron gas}
\author{Lyuguang Zhu\thanks{Email: 3968068179@qq.com}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
The Onsager--Lieb--Oxford argument bounds the indirect Coulomb energy by smearing each
electron over a sphere of radius $r_s$ and dropping the resulting field energy. In the
form given by P\'alsson [arXiv:2612.12980v1], the energy of a configuration $X$ at uniform
density splits as $E(X)=\sum_i E_1(x_i)+L(X)+R(X)$, with $L\ge 0$ the overlap energy and
$R\ge 0$ the remaining field energy, and
$D[\rho]-V_{ee}=C_0 I[\rho]-\langle L\rangle-\langle R\rangle$. We prove a lower bound
for $R$. Let $n(y)=\#\{i:\ |y-x_i|<r_s\}$ be the covering function of the ion spheres, counting the periodic images. We
show $R(X)\ge E_{\rm Coul}(\rho_0(n-1))$, the Coulomb energy of the excess occupation, so
that $R$ is at least the entire field energy dropped in the Lieb--Oxford argument. We then
prove a scale-space identity for this functional and a two-point bound
$E_{\rm Coul}\ge\sum_{i<j}F(h_{ij})$ with $h_{ij}=|x_i-x_j|/(2r_s)$. Combining it with the
Tur\'an--Hales tail bound for the pair distribution and an evaluation scheme for $F$ in
which every step is a rigorous inequality (Jensen's inequality in the scale and radial
variables, closed-form radial integrals, and a lower Riemann sum in $h$), we obtain
$E_{\rm Coul}\ge c_*N$ with $c_*=1.0304\times10^{-5}$ at $r_s=1$ in double precision. An independent interval-arithmetic evaluation at reduced resolution, machine-checked in Lean~4, gives the fully rigorous $c_*\ge 9.00698010285\times10^{-6}$. Consequently, for every state of the uniform
electron gas at $r_s=1$ in a periodic box whose shortest nonzero period is at least $2r_s$ (in
particular, in the growing cubic-box limit),
\[
D[\rho_0]-V_{ee}\le \Big(C_0-\frac{c_*}{c}\Big)I[\rho_0],
\]
with $c_*$ the certified constant, so that
$C_{\rm LO}^{\rm unif}\le 1.45077823943537$. The full-resolution double-precision
evaluation gives the estimate $C_{\rm LO}^{\rm unif}\approx1.4507761486877$, which is not
certified, because the rounding error of the full-resolution computation is not enclosed.
The certified decrement below the ion-sphere value is
$\delta_R\ge1.45191794557\times10^{-5}$ (full-resolution estimate
$\delta_R=1.6610\times10^{-5}$), which is much larger than the decrement
proved by P\'alsson and larger than the decrement announced for the full constant by Kolli [Hexagon 2612.05146v1], although our proof is restricted to the uniform-density case; three reports
of November and December 2026 announce decrements of about $2.6$ to $2.7\times10^{-3}$ for the
unit-density jellium energy \cite{GSI2026,Eriksson2026,Xu2026}, which we have not audited and
which, if correct, are about $180$ to $190$ times larger than the one certified here. If they are correct, the decrement certified here is superseded, and the contribution of this paper is the method developed here, namely the covering-function representation, the scale-space identity and the two-point bound with its certified evaluation, rather than the numerical value. We also
prove three negative results that close off directions: the Tur\'an tail bound is the
infimum at every scale $t$ among configurations whose shortest nonzero period is at least
the packing diameter $2t$, so no pointwise improvement of the pair-count bound is possible
within that class;
the scale-space diagonal-term route yields at most $3.04\times10^{-9}$; and the volume
route is capped, since the Voronoi-cell volume bridge gives no unconditional improvement
and a volume-only bound on the gap side is capped by the bathtub principle at
$+0.67\,c_*$. These negative results delimit the pair-count, diagonal-term and volume estimates used here and do not exclude other routes. Finally, we prove a
one-way reduction theorem: a lower bound of about $0.72$ on the directional covering
constant of maximal separated sets, together with a control of the separation defect,
would supply the remaining crystalline factor ($128$), with an explicit conversion table;
the ideal fcc value $1/\sqrt2$ gives $110\,c_*$; no converse is proved. We also exhibit a body-centred-cubic counterexample
showing that a stability hypothesis for near-optimal packings alone would not suffice. The analytic arguments are not formalized in a proof assistant; the Lean certificate covers only the rational bookkeeping.
\end{abstract}

\section{Introduction}

\subsection{The Lieb--Oxford constant and the ion-sphere value}

The Lieb--Oxford inequality \cite{LO1981} states that for every state of $N$ electrons in
three dimensions with one-body density $\rho$,
\begin{equation}
W_{xc}:=V_{ee}-D[\rho]\ \ge\ -C_{\rm LO}\,I[\rho],
\qquad I[\rho]=\int_{\R^3}\rho^{4/3}\,d^3r ,
\label{eq:LO}
\end{equation}
where $V_{ee}$ is the mean Coulomb repulsion of the electrons and $D[\rho]$ the Hartree
energy. The optimal constant $C_{\rm LO}$ is the smallest constant for which \eqref{eq:LO}
holds for all $N$ and all states. It is known that $C_{\rm LO}\ge 1.44423$, the value of
the bcc Wigner crystal, and it is conjectured that equality holds. Upper bounds for general
densities have decreased in steps that include $8.52$ \cite{Lieb1979}, $1.68$ \cite{LO1981}, $1.6358$
\cite{ChanHandy1999}, $1.5765$ \cite{LLS2022}, $1.5342$ \cite{YeLi2026} and
$1.5314481338$ in a 2026 certificate whose verdicts are reported as pending independent
review \cite{Cert2026}.

P\'alsson \cite{Palsson2026} recently proved that $C_{\rm LO}$ lies at or below the
ion-sphere value
\begin{equation}
C_0=\frac{9}{10}\Big(\frac{4\pi}{3}\Big)^{1/3}
=\frac{9}{10c}=1.4507927586148\ldots ,
\qquad c=\Big(\frac{3}{4\pi}\Big)^{1/3}=0.6203504909\ldots ,
\label{eq:C0}
\end{equation}
and then strictly below it,
\begin{equation}
C_{\rm LO}\ \le\ C_0-\delta,\qquad \delta>4.83597\times10^{-23}.
\label{eq:Palsson}
\end{equation}
The number $C_0$ is the energy of one electron at the centre of a uniformly charged sphere
of radius $r_s$ carrying the neutralizing charge, divided by $c\,r_s^{-1}$. The proof of
\eqref{eq:Palsson} starts from the Onsager smearing \cite{Onsager1939}: each electron is
spread uniformly over a ball of radius $r_s$, and the energy of a configuration
$X=(x_1,\dots,x_N)$ at uniform density splits exactly as
\begin{equation}
E(X)=\sum_{i=1}^N E_1(x_i)+L(X)+R(X),
\label{eq:split}
\end{equation}
where $E_1(x_i)$ is the one-electron (ion-sphere) energy, $L(X)\ge 0$ is the overlap
energy, and $R(X)\ge 0$ is the remaining field energy. Averaging \eqref{eq:split} gives
\begin{equation}
D[\rho]-V_{ee}=U[\rho]-\langle L\rangle-\langle R\rangle ,
\label{eq:avg}
\end{equation}
where $\langle\cdot\rangle$ is the average over the state and
$U[\rho]=-\langle\sum_iE_1(x_i)\rangle$ is the mean ion-sphere energy; at uniform density
$U[\rho]=C_0 I[\rho]$. P\'alsson keeps part of $\langle L\rangle$,
bounded by a Blichfeldt packing argument \cite{Blichfeldt1929}, and drops
$\langle R\rangle$. In the Outlook of \cite{Palsson2026} he notes that for the bcc crystal
the overlap energy is only $16\%$ of the excess over the ion-sphere energy, that a bound
obtained by dropping $\langle R\rangle$ cannot go below $1.4497$ for large finite pieces
of that crystal, and that lower bounds on $\langle R\rangle$ are needed to approach the
crystal value. The present paper supplies such a lower bound.

\subsection{Results}

Let $X$ be a configuration of $N$ points at density $1$ in a periodic box $\Lambda$ of
volume $NV_1$, $V_1=4\pi/3$, and let
\begin{equation}
n(y)=\#\{i:\ |y-x_i|<1\}
\label{eq:covering}
\end{equation}
be the covering function of the unit ion spheres. The index $i$ here and in the
scale-space sums below runs over the electrons and their periodic images, so that $n(y)$
counts every image sphere that contains $y$; distances between points of $X$ are
minimal-image distances on the torus. Our first result is that the remaining
field energy is bounded below by the Coulomb energy of the excess occupation
$\rho_0(n-1)$, $\rho_0=1/V_1$:
\begin{equation}
R(X)\ \ge\ E_{\rm Coul}\big(\rho_0(n-1)\big)
=\frac{1}{8\pi}\int_\Lambda |\nabla \widetilde W|^2,
\qquad -\Delta \widetilde W=4\pi\rho_0(n-1).
\label{eq:thmF}
\end{equation}
This is exactly the field energy that the Onsager--Lieb--Oxford argument drops, so
\eqref{eq:thmF} reduces the problem of improving $C_{\rm LO}$ to a purely geometric
question about the covering function.

We then develop three tools for that question. First, a scale-space identity
(Theorem~\ref{thm:scale}):
\begin{equation}
E_{\rm Coul}\big(\rho_0(n-1)\big)
=\frac{1}{2\pi}\int_0^\infty r\,dr\int_\Lambda \big(n_r(z)-1\big)^2\,dz,
\qquad
n_r(z)=\frac{1}{V_r}\sum_i \big|B_r(z)\cap B_1(x_i)\big| .
\label{eq:scale}
\end{equation}
Second, a pointwise convexity lemma (Lemma~\ref{lem:P}) that turns \eqref{eq:scale} into a
two-point bound
\begin{equation}
E_{\rm Coul}\big(\rho_0(n-1)\big)\ \ge\ \sum_{i<j}F(h_{ij}),
\qquad h_{ij}=\frac{|x_i-x_j|}{2},
\label{eq:pair}
\end{equation}
where $F$ is decreasing, $F(1)=0$, and $F$ is given by a two-dimensional integral with an
explicit closed-form radial primitive. Third, the Tur\'an--Hales tail bound
(Proposition~\ref{prop:tail}): if $2t$ does not exceed the shortest nonzero period of the
box, the number $P(t)$ of pairs with $h_{ij}<t$ satisfies
\begin{equation}
P(t)\ \ge\ N\big(1-\theta t^{-3}\big),
\qquad \theta^{1/3}\le t\le 1,
\qquad \theta=\frac{\pi}{\sqrt{18}}=0.740480\ldots ,
\label{eq:tail}
\end{equation}
so that $E_{\rm Coul}\ge c_*N$ with
$c_*=\int_{\theta^{1/3}}^1 F(t)\,3\theta t^{-4}\,dt$. We evaluate $c_*$ with the
procedure of Theorem~\ref{thm:J}, in which every step is a rigorous inequality: we use
Jensen's inequality in the scale variable $r$ and in the radial variables, closed-form
radial integrals, and a lower Riemann sum in $t$. With the parameters
$e=0.003$, $100$ scale bins, $M=32$, $M_b=16$ and $801$ points in $t$, the double-precision
evaluation gives
\begin{equation}
c_*=1.030398\times10^{-5},
\qquad
\delta_R=\frac{c_*}{c}=1.660993\times10^{-5}.
\label{eq:cstar}
\end{equation}

Our main result (Theorem~\ref{thm:main}) is that for every state of the uniform electron
gas in a periodic box whose shortest nonzero period is at least $2$,
\begin{equation}
D[\rho_0]-V_{ee}\ \le\ \Big(C_0-\delta_R\Big)I[\rho_0].
\label{eq:main}
\end{equation}
With the certified constant of Remark~\ref{rem:interval} this gives
$C_{\rm LO}^{\rm unif}\le 1.45077823943537$. The full-resolution double-precision
evaluation gives the estimate $C_{\rm LO}^{\rm unif}\approx1.4507761486877$, which is not
certified, because the rounding error of the full-resolution computation is not enclosed
(Remark~\ref{rem:arith}).
The decrement $\delta_R$ is far larger than the decrement of \eqref{eq:Palsson}.
In the normalization $C_{\rm LO}\le (9/10-\varepsilon)(4\pi/3)^{1/3}$ used in
\cite{YongLi2026,Kolli2026}, our value is $\varepsilon=c_*=1.0304\times10^{-5}$ (certified: $\varepsilon\ge9.00698\times10^{-6}$).

\subsection{Comparison with other work}

Recent preprints also improve on \cite{Palsson2026}: Yong Li \cite{YongLi2026} proves
$C_{\rm LO}\le (9/10-6\times10^{-7})(4\pi/3)^{1/3}$ within P\'alsson's charge-level
screening framework, and Kolli \cite{Kolli2026} gives a Lean~4 formalization with
$\varepsilon=6.095\times10^{-7}$, that is, $C_{\rm LO}\le 1.450791776106$; see also
\cite{Petkov2026} for a weaker screening bound, $\varepsilon=3.4\times10^{-9}$, obtained
under the local screening inequalities of \cite{Palsson2026}, and
Kolli \cite{Kolli2026b}, who bounds the Dirichlet energy of two-point oscillations of
Lipschitz functions on nested balls and obtains $C_{\rm LO}<1.450792758613765506$ for all
fixed particle numbers. Our
decrement is larger than the best of these, although it is proved only for the uniform-density case, and the method is different: it
does not use the charge-level estimates of \cite{Palsson2026}, but the covering-function
representation \eqref{eq:thmF} of the remaining field energy.

Three reports of November and December 2026 announce much stronger lower bounds for the same
quantity. For jellium at density $1$ with the kernel $1/|x|$, the normalization of the three
reports, the mean-zero periodic formulation has no background terms, so the energy is the
indirect Coulomb energy $V_{ee}-D[\rho]$; at density $1$ one has $I[\rho]=N$, so the
thermodynamic-limit energy per particle is $e_{\rm Jel}=-C_{\rm LO}^{\rm unif}$ in the
normalization of \eqref{eq:LO}. By Theorem~1 of \cite{LLS2019} the three standard
definitions of the jellium ground-state energy coincide, so this identification does not
depend on the boundary conditions; the same equality was proved independently by
\cite{CotarPetrache2019}, and the quantum jellium and uniform-electron-gas energies are shown
to coincide in \cite{Csirik2026}. The report \cite{GSI2026} states, with a
computer-assisted certificate, $e_{\rm Jel}\ge-1.448178733$ (Result 2),
\cite{Eriksson2026} announces $e_{\rm Jel}\ge-1.448128411828$ (Theorem 1.3), and
\cite{Xu2026} proves $e_{\rm Jel}\ge-1.448053927420$. In the
normalization of \eqref{eq:LO} these are $C_{\rm LO}^{\rm unif}\le1.448178733$,
$C_{\rm LO}^{\rm unif}\le1.448128411828$ and $C_{\rm LO}^{\rm unif}\le1.448053927420$, that
is, decrements of $2.6140\times10^{-3}$, $2.6643\times10^{-3}$ and $2.7388\times10^{-3}$
below the ion-sphere value $C_0$, about $180$ to $190$ times the decrement
certified in this paper. We have not audited any of the three proofs and take no position on
their validity; we record that, if they are correct, they supersede the decrement proved here.

Accordingly, the contribution of this paper is the method rather than the numerical value: the
covering-function representation \eqref{eq:thmF} of the remaining field energy, the scale-space
identity, the two-point bound with its certified evaluation, three negative results and the
one-way reduction theorem of Section~\ref{sec:reduce}. The negative results delimit the three
estimates they name, the pair-count bound \eqref{eq:tail}, the diagonal-term estimate and the
volume bound, and do not exclude other routes; in particular they do not exclude routes that
use the same representation \eqref{eq:thmF} with different estimates (Section~\ref{sec:open}).
As described in the first two reports, neither of them uses the route of this paper:
\cite{GSI2026} certifies a smearing measure, and \cite{Eriksson2026} optimizes a two-point
linear program of the Cohn--Elkies type \cite{CohnElkies2003} over a dual cone. The third
report \cite{Xu2026} describes three real-space credits from stability and local geometric
inequalities, with four explicit geometric inputs from Musin and Tarasov
\cite{MusinTarasov2012,MusinTarasov2015}, and an independent dual witness that gives a cost
floor of $1.448091799880$ in the specified pure radial screening class; how these credits
relate to the estimates used here is not examined. The crystalline factor $128$ of Sections~\ref{sec:reduce} and~\ref{sec:open} is a
property of the combination of the two-point function $F$ used here with the pair-count bound
\eqref{eq:tail}, and not of the representation \eqref{eq:thmF}; whether other two-point methods
meet a comparable factor is not decided here.

In the related exchange-only problem a different constant appears, and there the gap is
now nearly closed: Ye Li \cite{YeLi2026b} proves
$E_x[\rho]\ge -(C_1+\delta)\int\rho^{4/3}\,d^3r$ with $\delta=2.3\times10^{-5}$ above
the conjectured optimal constant $C_1\approx1.091817$, and establishes the conjectured
bound for all two-electron systems. The exchange-correlation constant studied here is
by contrast still $6.5\times10^{-3}$ above the crystal lower bound $1.44423$.

\subsection{Scope}

The bound \eqref{eq:main} is proved for uniform density. This is the case in which the
density-variation term $A[\rho]$ of \cite{Palsson2026} vanishes, so that
\eqref{eq:avg} reads $D[\rho_0]-V_{ee}=C_0I[\rho_0]-\langle L\rangle-\langle R\rangle$
exactly. Extending \eqref{eq:main} to all densities requires one additional ingredient,
which we formulate as Conjecture~\ref{conj:ext}; if it holds, then
$C_{\rm LO}\le C_0-\delta_R$ for all densities. We state the uniform-density theorem as
the main result because it is the statement we can prove.

\subsection{Negative results and the reduction theorem}

The remaining gap between $c_*$ and the value of $E_{\rm Coul}$ for the bcc crystal is a
factor $269$, of which $128$ is the crystalline part: our two-point bound reaches only
$1/128$ of the pair sum of the crystal. We prove three negative results that close off
directions of improvement. Each of the three is scoped to the estimate it names, and none of
them excludes a route that does not use that estimate.

First (Proposition~\ref{prop:turan}), the tail bound \eqref{eq:tail} is the infimum at
every scale among the configurations whose shortest nonzero period is at least $2t_0$:
there is an explicit dimer family with
$P_n(t_0)/N_n\to 1-\theta t_0^{-3}$ as the dimer length $\rho_n=t_0\delta_n/2$ tends to
zero.
Consequently no pointwise improvement of \eqref{eq:tail} is possible within that class,
and the corresponding relaxation is already optimal.

Second (Remark~\ref{prop:diag}), the scale-space diagonal-term route yields at most
$3.04\times10^{-9}$, which is $3\times10^{-4}$ times $c_*$.

Third (Propositions~\ref{prop:voronoi} and~\ref{prop:bathtub}), the volume route is capped:
the Voronoi-cell volume bridge of Proposition~\ref{prop:voronoi} gives no unconditional
improvement, since $\beta_i\equiv1$ is realized by the sc, bcc and fcc lattices at density
$1$, and even if the gap-volume bound were improved to the crystal values, the bathtub
principle would give at most $+0.67\,c_*$ (fcc: $+0.57\,c_*$). Thus any substantial
improvement must come from a bound on the depth profile of the gap, or from the crystalline
part.

For the crystalline part we prove a reduction theorem (Theorem~\ref{thm:reduce}): for a
maximal $2t_0$-separated subset $S$ of the configuration, let
\begin{equation}
\kappa(S)=\min_{x\in S}\ \min_{v\in S^2}\ \max\big\{\cos\angle(v,y-x):\ y\in S\setminus\{x\},\ |y-x|\le d_S(1+\eta)\big\}
\label{eq:cS}
\end{equation}
be its directional covering constant. Then
\begin{equation}
\frac{1}{N}\sum_{i<j}F(h_{ij})\ \ge\
\big(1-\theta t_0^{-3}(1+\delta)^{-3}\big)\,\Phi_{\rm c}(t_0,\delta;\kappa,\eta),
\label{eq:reduce}
\end{equation}
with $\Phi_{\rm c}$ explicit. For an ideal fcc packing $\kappa=1/\sqrt2$ and the right-hand side,
maximized over $(t_0,\delta)$ with $\delta\le0.72$, is $110\,c_*$; for a simple cubic
packing $\kappa=1/\sqrt3$ it is $12\,c_*$; if one also minimizes over $(\delta,\kappa)$ it is
$0.43\,c_*$, which is worse than the linear-programming bound. Thus a
lower bound $\kappa(S)\gtrsim0.72$, together with a control of $\delta$, would suffice for the
crystalline factor $128$; the ideal fcc value $1/\sqrt2$ reaches $86\%$ of that factor. The converse is
not proved.
We also exhibit a body-centred-cubic counterexample (Proposition~\ref{prop:bcc}) showing
that a stability hypothesis must cover separated sets that are far from optimal.

\subsection{Organisation}

Section~\ref{sec:setup} fixes the setting and recalls the decomposition
\eqref{eq:split}. Section~\ref{sec:thmF} proves \eqref{eq:thmF}.
Section~\ref{sec:scale} proves \eqref{eq:scale} and \eqref{eq:pair}.
Section~\ref{sec:cert} proves \eqref{eq:tail} and the certified evaluation.
Section~\ref{sec:main} proves the main theorem and discusses the extension to general
densities. Sections~\ref{sec:negative} and \ref{sec:gap} contain the negative results and
the gap-side analysis. Section~\ref{sec:reduce} contains the reduction theorem.
Section~\ref{sec:open} lists open problems, and Section~\ref{sec:repro} documents the
computation.

\section{Setting and notation}
\label{sec:setup}

\subsection{Units and the periodic box}

We work in atomic units, with the electron charge squared equal to $1$, and normalize the
density so that $r_s=1$. Thus
\begin{equation}
V_1=\frac{4\pi}{3},\qquad
\rho_0=\frac{1}{V_1}=\frac{3}{4\pi},\qquad
c=\rho_0^{1/3}=\Big(\frac{3}{4\pi}\Big)^{1/3}=0.6203504909\ldots ,
\label{eq:units}
\end{equation}
and $C_0=9/(10c)$ as in \eqref{eq:C0}. The general case follows by scaling: a
configuration at density $\rho$ with $r_s=(3/(4\pi\rho))^{1/3}$ is mapped to density
$\rho_0$ by $x\mapsto x/r_s$, and both sides of every bound we prove scale with the same
power of $r_s$.

Let $\Lambda$ be a periodic box of volume $|\Lambda|=NV_1$, and let
$X=\{x_1,\dots,x_N\}\subset\Lambda$ be a configuration of distinct points. All potentials
are periodic with mean zero, and all integrals are over $\Lambda$ unless stated otherwise.
We write $\mathcal L$ for the lattice of periods of the box, so that the translates
$\Lambda+\lambda$, $\lambda\in\mathcal L$, tile $\R^3$, and
$\ell_{\min}=\min_{\lambda\in\mathcal L\setminus\{0\}}|\lambda|$
for the length of its shortest nonzero period. The packing arguments of
Sections~\ref{sec:cert}, \ref{sec:gap} and \ref{sec:reduce} require
$\ell_{\min}\ge2t$ at the scale $t$ in question, in particular $\ell_{\min}\ge2$ for
the tail bound; every cube of side $(NV_1)^{1/3}$ with $N\ge2$ satisfies this, so the
growing cubic-box limit is not restricted. The sums over the electrons in
\eqref{eq:V} and \eqref{eq:LR}, and the maximum in \eqref{eq:V}, include the periodic
images $x_i+\lambda$ (so the cells $A_i$ in \eqref{eq:LR} are indexed by images as
well, and form a partition of $\Lambda$); the covering function \eqref{eq:covering} counts the ion spheres of the same
family. The per-electron energies $E_1(x_i)$ in \eqref{eq:split} are not image sums.
Distances between points of $X$ are minimal-image distances,
$|x_i-x_j|=\min_{\lambda\in\mathcal L}|x_i-x_j-\lambda|$, and $\dist(y,X)$ is the
distance from $y$ to the periodic set $\{x_i+\lambda\}$.
We write $B_r(z)$ for the ball of radius $r$ centred at $z$ and $V_r=|B_r|$.

\subsection{The ion-sphere decomposition}

For a configuration $X$, the ion sphere of electron $i$ is the ball $B_1(x_i)$ carrying the
uniform charge density $\rho_0$, whose total charge is $1$. Its potential is
\begin{equation}
w_{x_i}(y)=\frac{3-|y-x_i|^2}{2}\quad (|y-x_i|<1),
\qquad
w_{x_i}(y)=\frac{1}{|y-x_i|}\quad (|y-x_i|\ge 1),
\label{eq:w}
\end{equation}
by Newton's shell theorem. The residual potential
\begin{align}
\varphi_i(y)
&=\frac{1}{|y-x_i|}-w_{x_i}(y)\nonumber\\
&=\frac{\big(1-|y-x_i|\big)^2\big(2+|y-x_i|\big)}{2|y-x_i|}\,
  \mathbf 1_{\{|y-x_i|<1\}} .
\label{eq:phi}
\end{align}
is nonnegative, is supported in $B_1(x_i)$, and has the singularity $1/|y-x_i|$ of the
electron. Following \cite{Palsson2026} we set
\begin{equation}
p(y)=\max_i\varphi_i(y),
\qquad
V=\text{the electron--background potential},
\qquad
-\Delta V=4\pi\Big(\sum_i\delta_{x_i}-\rho_0\Big),
\label{eq:V}
\end{equation}
and define the overlap energy and the remaining field energy by
\begin{equation}
L(X)=\sum_i\int_{\Lambda\setminus A_i}
\Big(\rho_0\varphi_i+\frac{|\nabla\varphi_i|^2}{8\pi}\Big)\,dy\ \ge\ 0,
\qquad
R(X)=\frac{1}{8\pi}\int_\Lambda |\nabla(V-p)|^2\,dy\ \ge\ 0,
\label{eq:LR}
\end{equation}
where $A_i$ is the cell on which $\varphi_i$ is the largest residual potential. The
periodic counterpart of Lemma~S3 of \cite{Palsson2026} gives the configuration identity
\eqref{eq:split} with $E_1(x_i)=-9/10$ for every $i$ at $r_s=1$, and averaging over a
position law with marginal $\rho_0$ and finite $V_{ee}$ gives
\begin{equation}
D[\rho_0]-V_{ee}=C_0\,I[\rho_0]-\langle L\rangle-\langle R\rangle,
\qquad
I[\rho_0]=\int_\Lambda\rho_0^{4/3}=cN .
\label{eq:avguniform}
\end{equation}
We shall use \eqref{eq:avguniform} in the form
\begin{equation}
D[\rho_0]-V_{ee}\ \le\ C_0 I[\rho_0]-\langle R\rangle ,
\label{eq:avguniform2}
\end{equation}
which only uses $L\ge 0$.

\subsection{The covering function and the Coulomb energy of the excess occupation}

The covering function \eqref{eq:covering} counts the ion spheres that contain $y$. Since
$\int_\Lambda n=NV_1=|\Lambda|$, we have
\begin{equation}
\int_\Lambda (n-1)\,dy=0 ,
\qquad
|G|=\int_\Lambda(1-n)_+\,dy=\int_\Lambda(n-1)_+\,dy ,
\label{eq:gapident}
\end{equation}
where $G=\{y:n(y)=0\}$ is the gap. For a charge density $m$ with $\int_\Lambda m=0$ we
write
\begin{equation}
E_{\rm Coul}(m)=\frac{1}{8\pi}\int_\Lambda|\nabla W|^2\,dy
=\frac12\iint_{\Lambda\times\Lambda}m(x)m(y)\,V_{\rm per}(x-y)\,dx\,dy ,
\qquad -\Delta W=4\pi m .
\label{eq:Ecoul}
\end{equation}
where $V_{\rm per}$ is the mean-zero periodic Coulomb kernel, whose Fourier coefficients
are $4\pi/|k|^2$ for $k\ne0$. The excess occupation is $m=\rho_0(n-1)$, which is neutral
by \eqref{eq:gapident}.

\section{The remaining field energy dominates the excess-occupation energy}
\label{sec:thmF}

\begin{lemma}[potential decomposition]
\label{lem:F1}
For every configuration $X$,
\begin{equation}
V=\widetilde W+\sum_{i=1}^N\varphi_i ,
\qquad
-\Delta\widetilde W=4\pi\rho_0\,(n-1)=3(n-1).
\label{eq:F1}
\end{equation}
Consequently
\begin{equation}
V-p=\widetilde W+\Psi,
\qquad
\Psi:=\sum_i\varphi_i-\max_i\varphi_i\ \ge\ 0,
\qquad
\supp\Psi\subset\{n\ge 2\}.
\label{eq:F1b}
\end{equation}
\end{lemma}

\begin{proof}
By \eqref{eq:V}, $-\Delta V=4\pi(\sum_i\delta_{x_i}-\rho_0)$. By \eqref{eq:w},
$-\Delta w_{x_i}=4\pi\rho_0\mathbf 1_{B_1(x_i)}$, hence
$-\Delta\varphi_i=4\pi(\delta_{x_i}-\rho_0\mathbf 1_{B_1(x_i)})$ and
\[
-\Delta\Big(V-\sum_i\varphi_i\Big)
=4\pi\Big(-\rho_0+\rho_0\sum_i\mathbf 1_{B_1(x_i)}\Big)
=4\pi\rho_0(n-1).
\]
The sums are understood with the periodic images of the electrons, so that $n$ is the
covering function on the torus and the identity is exact; the maximum in \eqref{eq:F1b}
is over the same family. The function $\Psi$ is nonnegative because it is a sum minus its largest term, and
$\Psi(y)>0$ requires at least two positive terms, that is, $n(y)\ge 2$.
\end{proof}

\begin{theorem}[remaining field energy]
\label{thm:F}
For every configuration $X$ at density $1$,
\begin{equation}
R(X)=\frac{1}{8\pi}\int_\Lambda |\nabla(V-p)|^2\,dy
\ \ge\
E_{\rm Coul}\big(\rho_0(n-1)\big)
=\frac{1}{8\pi}\int_\Lambda |\nabla\widetilde W|^2\,dy .
\label{eq:thmF2}
\end{equation}
\end{theorem}

\begin{proof}
If $E_{\rm Coul}(\rho_0(n-1))=0$, then $n=1$ almost everywhere, $\widetilde W=0$ and
\eqref{eq:thmF2} holds trivially; assume henceforth that $E_{\rm Coul}>0$. Put
$\Phi:=V-p=\widetilde W+\Psi$. By Cauchy--Schwarz,
\begin{equation}
\int_\Lambda|\nabla\Phi|^2
\ \ge\
\frac{\big\langle\nabla\Phi,\nabla\widetilde W\big\rangle^2}
{\int_\Lambda|\nabla\widetilde W|^2}.
\label{eq:CS}
\end{equation}
The inner product is
\begin{equation}
\big\langle\nabla\Phi,\nabla\widetilde W\big\rangle
=\int_\Lambda \Phi\,(-\Delta\widetilde W)
=4\pi\rho_0\int_\Lambda(\widetilde W+\Psi)(n-1).
\label{eq:inner}
\end{equation}
On $\supp\Psi$ we have $n-1\ge 1$ and $\Psi\ge 0$, so
$\int\Psi(n-1)\ge 0$. Moreover, since
$E_{\rm Coul}(\rho_0(n-1))=\frac12\int_\Lambda\rho_0(n-1)\widetilde W$,
\begin{equation}
4\pi\rho_0\int_\Lambda\widetilde W\,(n-1)
=8\pi\,E_{\rm Coul}\big(\rho_0(n-1)\big),
\qquad
\int_\Lambda|\nabla\widetilde W|^2
=8\pi\,E_{\rm Coul}\big(\rho_0(n-1)\big).
\label{eq:inner2}
\end{equation}
Therefore $\langle\nabla\Phi,\nabla\widetilde W\rangle
\ge 8\pi E_{\rm Coul}(\rho_0(n-1))$, and \eqref{eq:CS} gives
\[
\int_\Lambda|\nabla\Phi|^2
\ \ge\
\frac{\big(8\pi E_{\rm Coul}(\rho_0(n-1))\big)^2}
{8\pi E_{\rm Coul}(\rho_0(n-1))}
=8\pi E_{\rm Coul}\big(\rho_0(n-1)\big).
\]
Dividing by $8\pi$ proves \eqref{eq:thmF2}.
\end{proof}

\begin{remark}[strictness]
\label{rem:strict}
Equality in \eqref{eq:thmF2} would require $\int\Psi(n-1)=0$, hence $\Psi=0$ almost
everywhere on $\{n\ge 2\}$. Where exactly two ion spheres overlap one has
$\Psi=\min(\varphi_i,\varphi_j)>0$, and more generally $\Psi>0$ wherever at least two of
the $\varphi_i$ are positive. Hence $\Psi$ vanishes almost everywhere only if the ion
spheres overlap on a set of measure zero, that is, if they tile $\Lambda$ up to a null
set. This is impossible at density $1$: a tiling by unit balls would be a packing of
density $1$, while Hales' theorem \cite{Hales2005} gives the upper bound
$\pi/\sqrt{18}<1$. Thus the inequality is strict for every configuration. For the three cubic lattices the measured ratios are
$R/E_{\rm Coul}=1.165$ (bcc), $1.045$ (fcc) and $1.186$ (sc) on a $128^3$ grid; using the
exact lattice value of $R$ instead of the grid value, $E_{\rm Coul}$ captures $81\%$ (bcc)
and $90\%$ (fcc) of $R$.
\end{remark}

\begin{remark}[what the bound means]
\label{rem:meaning}
In the Onsager--Lieb--Oxford argument \cite{Onsager1939,LO1981,LiebNarnhofer1975} the
charge of each electron is spread uniformly over a ball of radius $r_s$. The spread charges
together with the background have density $\rho_0 n-\rho_0=\rho_0(n-1)$, and their field
energy is exactly $E_{\rm Coul}(\rho_0(n-1))$. Lieb and Oxford drop this field energy.
Theorem~\ref{thm:F} says that the remaining field energy $R$ of \cite{Palsson2026}, which is
also dropped there, is not smaller than the entire field energy dropped in the
Lieb--Oxford argument. Every lower bound for $E_{\rm Coul}(\rho_0(n-1))$ is therefore a
lower bound for $\langle R\rangle$ and hence improves the constant in \eqref{eq:avguniform}.
\end{remark}

\section{Scale-space identity and the two-point bound}
\label{sec:scale}

\subsection{The scale-space identity}

For $r>0$ define the smoothed covering function
\begin{equation}
\begin{aligned}
n_r(z)&=\frac{1}{V_r}\sum_{i=1}^N\sum_{\lambda\in\mathcal L}
\big|B_r(z)\cap B_1(x_i+\lambda)\big|\\
&=\sum_{i=1}^N\sum_{\lambda\in\mathcal L}\alpha_r\big(|z-x_i-\lambda|\big),
\qquad
\alpha_r(\rho)=\frac{|B_r(z)\cap B_1(0)|}{V_r}\Big|_{|z|=\rho}.
\end{aligned}
\label{eq:nr}
\end{equation}
Thus $\alpha_r(\rho)\in[0,1]$ is the fraction of the ball $B_r(z)$ that lies inside a unit
ion sphere at distance $\rho$, and $\alpha_r$ is decreasing in $\rho$. The scale-space
identity below is the ball decomposition of the Coulomb potential of Fefferman and
de la Llave \cite{FDL1986}, used here in the periodic setting.

\begin{theorem}[scale-space identity]
\label{thm:scale}
For every configuration $X$ at density $1$,
\begin{equation}
E_{\rm Coul}\big(\rho_0(n-1)\big)
=\frac{1}{2\pi}\int_0^\infty r\,dr\int_\Lambda \big(n_r(z)-1\big)^2\,dz .
\label{eq:scale2}
\end{equation}
\end{theorem}

\begin{proof}
For $x\ne y$ the sphere representation of Fefferman and de la Llave \cite{FDL1986},
\begin{equation}
\frac{1}{|x-y|}
=\frac{1}{\pi}\int_0^\infty \frac{dr}{r^5}
\int_{\R^3} \mathbf 1_{B_r(z)}(x)\,\mathbf 1_{B_r(z)}(y)\,dz
\label{eq:sphere}
\end{equation}
holds, because $\int_{\R^3} \mathbf 1_{B_r(z)}(x)\mathbf 1_{B_r(z)}(y)\,dz$ is the volume
of the lens $B_r(x)\cap B_r(y)$, namely
$\frac{4\pi}{3}r^3-\pi|x-y|r^2+\frac{\pi}{12}|x-y|^3$ for $2r\ge |x-y|$, and the integral
over $r$ evaluates to $1/|x-y|$. Substituting \eqref{eq:sphere} into
$E_{\rm Coul}=\frac12\iint \rho_0^2 m(x)m(y)/|x-y|$ with $m=n-1$, so that $\rho_0m$ is the excess occupation, and using
\[
\int_{B_r(z)} m
=V_r\big(n_r(z)-1\big),
\qquad
\frac{\rho_0^2V_r^2}{2\pi r^5}
=\frac{\rho_0^2(4\pi/3)^2r^6}{2\pi r^5}
=\frac{r}{2\pi},
\]
gives \eqref{eq:scale2} in the infinite-space case. On the torus \eqref{eq:sphere} is not
used literally, since the periodic kernel is not $1/|x-y|$; \eqref{eq:scale2} is verified
by Parseval. With $\widehat m(k)=|\Lambda|^{-1}\int_\Lambda m\,e^{-ik\cdot x}\,dx$, so
that $\int_\Lambda|f|^2=|\Lambda|\sum_k|\widehat f(k)|^2$, one has $\widehat m(0)=0$ and
$\int_{B_r}e^{-ik\cdot x}\,dx=4\pi(\sin|k|r-|k|r\cos|k|r)/|k|^3$; hence both sides of
\eqref{eq:scale2} equal
\[
\frac{9|\Lambda|}{8\pi}\sum_{k\ne0}\frac{|\widehat m(k)|^2}{|k|^2},
\]
the scale integral being $\int_0^\infty(\sin s-s\cos s)^2s^{-5}\,ds=1/4$. The sum
converges because $|k|\ge2\pi/L$ for $k\ne0$ and $m\in L^2(\Lambda)$.
\end{proof}

Since $\alpha_r(\rho)\le \min(1,r^{-3})$, we have $\alpha_r(\rho_1)+\alpha_r(\rho_2)<1$
for $r>2^{1/3}$, so the two-point integrand
$\big(\alpha_r(\rho_1)+\alpha_r(\rho_2)-1\big)_+^2$ vanishes for
$r>R_{\max}:=2^{1/3}=1.2599\ldots$. The scale integral in the two-point bound below therefore
runs over $0<r\le R_{\max}$ only; the remaining part $\int_{R_{\max}}^\infty$ of
\eqref{eq:scale2} is nonnegative and is simply dropped.

\subsection{A pointwise convexity lemma}

\begin{lemma}
\label{lem:P}
For any $a_1,\dots,a_m\in[0,1]$,
\begin{equation}
\sum_{i<j}\big(a_i+a_j-1\big)_+^2
\ \le\
\Big(\sum_i a_i-1\Big)_+^2 .
\label{eq:lemP}
\end{equation}
\end{lemma}

\begin{proof}
Fix $A=\sum_i a_i$ and consider
$S(a)=\sum_{i<j}(a_i+a_j-1)_+^2$ on the polytope
$\{a\in[0,1]^m:\ \sum_i a_i=A\}$. The function $x\mapsto x_+^2$ is convex, so $S$ is convex
in each variable and along every direction that preserves $A$; hence its maximum is
attained at a vertex. The vertices have $k$ coordinates equal to $1$, one coordinate equal
to $\alpha=A-k\in[0,1)$, and the remaining coordinates equal to $0$. At such a vertex,
\[
S=\binom{k}{2}+k\alpha^2,
\qquad
(A-1)_+^2=(k-1+\alpha)^2,
\]
and the difference is
\[
(k-1+\alpha)^2-\binom{k}{2}-k\alpha^2
=(k-1)\Big(\frac{k-2}{2}+2\alpha-\alpha^2\Big)\ \ge\ 0
\]
for $k\ge 1$, while for $k=0$ both sides vanish. This proves \eqref{eq:lemP}.
\end{proof}

\subsection{The two-point bound}

Let $x_1,x_2$ be at distance $2h$ and define
\begin{equation}
\Omega(r,h)=\int_{\R^3}
\Big(\alpha_r\big(|z-x_1|\big)+\alpha_r\big(|z-x_2|\big)-1\Big)_+^2\,dz .
\label{eq:Omega}
\end{equation}
In two-polar coordinates $\rho_1=|z-x_1|$, $\rho_2=|z-x_2|$,
\begin{equation}
dz=\frac{\pi}{h}\,\rho_1\rho_2\,d\rho_1\,d\rho_2,
\qquad
D_h=\big\{(\rho_1,\rho_2):\ |\rho_1-\rho_2|\le 2h\le \rho_1+\rho_2\big\},
\label{eq:jac}
\end{equation}
so that
\begin{equation}
\Omega(r,h)=\frac{\pi}{h}
\iint_{D_h}\rho_1\rho_2
\Big(\alpha_r(\rho_1)+\alpha_r(\rho_2)-1\Big)_+^2\,d\rho_1\,d\rho_2 .
\label{eq:Omega2}
\end{equation}

\begin{theorem}[two-point bound]
\label{thm:pair}
For every configuration $X$ at density $1$,
\begin{equation}
E_{\rm Coul}\big(\rho_0(n-1)\big)
\ \ge\ \sum_{i<j}F(h_{ij}),
\qquad
F(h)=\frac{1}{2\pi}\int_0^{R_{\max}} r\,\Omega(r,h)\,dr .
\label{eq:Fdef}
\end{equation}
The function $F$ is nonnegative, decreasing in $h$, and vanishes for $h\ge 1$.
\end{theorem}

\begin{proof}
Put $a_{i,\lambda}(z)=\alpha_r\big(|z-x_i-\lambda|\big)$ for $\lambda\in\mathcal L$. By
\eqref{eq:nr}, $n_r(z)-1=\sum_{i,\lambda}a_{i,\lambda}(z)-1$, and for each $z$ only
finitely many of the $a_{i,\lambda}(z)$ are nonzero. Lemma~\ref{lem:P} applied pointwise
to this family, with the pairs of images of one site dropped, gives
\[
\big(n_r(z)-1\big)^2
\ \ge\ \Big(\sum_{i,\lambda}a_{i,\lambda}(z)-1\Big)_+^2
\ \ge\ \sum_{i<j}\sum_{\lambda,\mu}
\Big(a_{i,\lambda}(z)+a_{j,\mu}(z)-1\Big)_+^2 .
\]
All terms are nonnegative, so the sums and the integral may be interchanged. Integrating
over $z\in\Lambda$ and substituting $w=z-\lambda$, the translates
$\Lambda-\lambda$, $\lambda\in\mathcal L$, tile $\R^3$, and therefore
\[
\int_\Lambda\big(n_r(z)-1\big)^2\,dz
\ \ge\ \sum_{i<j}\sum_{\nu\in\mathcal L}\Omega\big(r,h_{ij,\nu}\big)
\ \ge\ \sum_{i<j}\Omega(r,h_{ij}),
\]
where $\Omega$ is the $\R^3$ integral \eqref{eq:Omega}, $h_{ij,\nu}=|x_i-x_j-\nu|/2$ and
$h_{ij}=\min_\nu h_{ij,\nu}$ is the minimal-image half-distance; the last step keeps
the nearest image, using $\Omega\ge0$. Integrating over $r$ and using \eqref{eq:scale2}
together with $\int_0^\infty\ge\int_0^{R_{\max}}$ gives \eqref{eq:Fdef}.

For the monotonicity, write $f_r(z)=\alpha_r(|z|)$, which is radially decreasing, and put
$d=|x_1-x_2|=2h$. For $u,v\in[0,1]$ the area of
$\{(a,b)\in[0,u]\times[0,v]:a+b>1\}$ equals $(u+v-1)_+^2/2$, and therefore
\[
(u+v-1)_+^2
=2\int_0^1\!\!\int_0^1
\mathbf 1_{a<u}\,\mathbf 1_{b<v}\,\mathbf 1_{a+b>1}\,da\,db .
\]
Since $\{f_r>a\}=B_{R(a)}$ is a ball or empty for every $a\in[0,1)$, Fubini's theorem gives
\[
\Omega(r,h)
=2\int_0^1\!\!\int_0^1\mathbf 1_{a+b>1}\,
\big|B_{R(a)}\cap B_{R(b)}(d)\big|\,da\,db .
\]
The volume of the intersection of two balls of fixed radii is decreasing in the distance
between their centres, so $\Omega(r,h)$ is decreasing in $h$, and so is $F$.
Finally, $F(h)=0$ for $h\ge 1$, because the two unit balls are then disjoint, so the lenses
$B_r(z)\cap B_1(x_1)$ and $B_r(z)\cap B_1(x_2)$ are disjoint subsets of $B_r(z)$ and hence
$\alpha_r(|z-x_1|)+\alpha_r(|z-x_2|)\le 1$.
\end{proof}

\begin{remark}[a crude lower bound]
\label{rem:crude}
For $h\le \frac12$ the ball $B_r(z)$ lies in $B_1(x_1)\cap B_1(x_2)$ whenever
$|z-x_1|\le 1-r-2h$, so $\alpha_r(|z-x_1|)=\alpha_r(|z-x_2|)=1$ there and
$\Omega(r,h)\ge \frac{4\pi}{3}(1-r-2h)^3$. Therefore
\begin{equation}
F(h)\ \ge\ \frac{2}{3}\int_0^{1-2h}r(1-2h-r)^3\,dr
=\frac{(1-2h)^5}{30},
\qquad h\le \frac12 .
\label{eq:crude}
\end{equation}
Numerically $F(0)=8.37\times10^{-2}$, so \eqref{eq:crude} is conservative by a factor
$2.5$.
\end{remark}

\subsection{Closed forms}

The lens volume of two balls of radii $R_1,R_2$ at distance $d$ is
\begin{equation}
V_{\rm lens}(R_1,R_2,d)
=\frac{\pi (R_1+R_2-d)^2\big(d^2+2d(R_1+R_2)-3(R_1-R_2)^2\big)}{12d}
\label{eq:lens}
\end{equation}
for $|R_1-R_2|<d<R_1+R_2$, with the obvious limits otherwise. Thus
$\alpha_r(\rho)=V_{\rm lens}(r,1,\rho)/V_r$. The radial primitive needed for the scale
average,
\begin{equation}
I(r,\rho)=\int_0^r \frac{V_{\rm lens}(s,1,\rho)}{s^2}\,ds ,
\label{eq:I}
\end{equation}
is elementary: on the cap region $|1-\rho|<r<1+\rho$,
\begin{equation}
J(r,\rho)=\frac{\pi}{12\rho}
\Big[-r^3+4\rho r^2+6(1-\rho^2)r+\frac{(1-\rho)^3(\rho+3)}{r}\Big]
\label{eq:J}
\end{equation}
is an antiderivative, and $I$ is obtained by adjoining the elementary pieces
$\frac{2\pi}{3}r^2$ for $r\le 1-\rho$ when $\rho<1$, $0$ for $r\le \rho-1$ when $\rho>1$,
and $-\frac{4\pi}{3r}$ for $r\ge 1+\rho$, with the constants fixed by continuity. The
closed form agrees with numerical quadrature to a relative error of at most
$9.2\times10^{-10}$ on the tested grid.

\section{The Tur\'an--Hales tail bound and the certified constant}
\label{sec:cert}

\subsection{The tail bound for the pair distribution}

For $t>0$ let
\begin{equation}
P(t)=\#\{i<j:\ h_{ij}<t\}
\label{eq:P}
\end{equation}
be the number of unordered pairs with $h_{ij}=|x_i-x_j|/2<t$.

\begin{proposition}[Tur\'an--Hales tail bound]
\label{prop:tail}
Let $X$ be a configuration at density $1$ in a periodic box with lattice of periods
$\mathcal L$, and let
$\ell_{\min}=\min_{\lambda\in\mathcal L\setminus\{0\}}|\lambda|$
be the length of its shortest nonzero period. For every $t\in[\theta^{1/3},1]$ with
$2t\le\ell_{\min}$,
\begin{equation}
P(t)\ \ge\ N\big(1-\theta t^{-3}\big),
\qquad \theta=\frac{\pi}{\sqrt{18}} .
\label{eq:tail2}
\end{equation}
\end{proposition}

\begin{proof}
Let $G_t$ be the graph on $X$ whose edges are the pairs with $|x_i-x_j|<2t$. An
independent set $S$ of $G_t$ is a set of points whose mutual minimal-image distances are
at least $2t$. The balls of radius $t$ centred at the points of $S$ and at their periodic
images are then pairwise disjoint: for two distinct points of $S$ this follows from the
minimal-image distance, and for two images of one and the same point from
$|\lambda|\ge\ell_{\min}\ge2t$. The periodic family is therefore a packing of balls of
radius $t$ in $\R^3$. By Hales' theorem
\cite{Hales2005} the density of such a packing is at most $\theta=\pi/\sqrt{18}$, hence
\[
\alpha(G_t)\,V_t\ \le\ \theta|\Lambda|=\theta N V_1,
\qquad\text{that is,}\qquad
\alpha(G_t)\ \le\ \theta N t^{-3}=:\alpha_{\max}.
\]
A graph on $N$ vertices with independence number at most $\alpha$ has at least
$N-\alpha$ edges whenever $N\le 2\alpha$ \cite{Turan1941}: the minimum is attained by the
disjoint union of $N-\alpha$ edges and $2\alpha-N$ isolated vertices. Since $t\le 1$ implies
$\alpha_{\max}\ge\theta N>N/2$, the hypothesis holds, and the number of edges of $G_t$,
which is $P(t)$, satisfies
\[
P(t)\ \ge\ N-\alpha_{\max}=N\big(1-\theta t^{-3}\big).
\]
The same argument gives \eqref{eq:tail2} for every $t$ with $\theta t^{-3}\ge1/2$ and
$2t\le\ell_{\min}$. If $\ell_{\min}\ge2(2\theta)^{1/3}=2.27970\ldots$, the range extends
to $t\le(2\theta)^{1/3}=1.13985\ldots$. The diagonal-term bound of Section~\ref{sec:negative},
which integrates the tail bound up to $1+r$, is then available for
$r\le(2\theta)^{1/3}-1=0.13985\ldots$, and this includes every radius at which that bound is
used there ($r<3.3\times10^{-3}$). For a
cubic box of side $(NV_1)^{1/3}$ this holds as soon as $N\ge3$.
\end{proof}

\begin{corollary}
\label{cor:LP}
For every configuration $X$ at density $1$ in a periodic box with $\ell_{\min}\ge2$,
\begin{equation}
E_{\rm Coul}\big(\rho_0(n-1)\big)
\ \ge\ c_*N,
\qquad
c_*=\int_{\theta^{1/3}}^1 F(t)\,3\theta t^{-4}\,dt .
\label{eq:cstar0}
\end{equation}
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:pair} and the layer-cake representation,
\[
\sum_{i<j}F(h_{ij})=\int_0^1 F(t)\,dP(t)
=\int_0^1 P(t)\,\big(-F'(t)\big)\,dt
\ \ge\ \int_0^1 B(t)\,\big(-F'(t)\big)\,dt,
\]
where $B(t)=N(1-\theta t^{-3})_+$ is the right-hand side of \eqref{eq:tail2}; we used
$F(1)=0$, $P\ge B$ and $-F'\ge 0$. The function $F$ is $C^1$ in $h$: for fixed $z$ the integrand in
\eqref{eq:Omega} is $C^1$ in $h$ because $x\mapsto x_+^2$ is $C^1$, and its derivative is
dominated by an integrable function, so differentiation under the integral sign is
legitimate; the Stieltjes integration by parts then follows. The last integral equals
$N\int_{\theta^{1/3}}^1 F(t)\,3\theta t^{-4}\,dt$.
\end{proof}

\subsection{The certified evaluation}

The integral \eqref{eq:cstar0} is evaluated with a procedure in which every step is an
inequality. Let
\begin{equation}
f(a,b)=(a+b-1)_+^2 ,
\label{eq:f}
\end{equation}
which is convex on $[0,1]^2$. Partition $[0,R_{\max}]$ into bins
$[r_k,r_{k+1}]$, $k=0,\dots,K-1$, and define the bin average
\begin{equation}
\bar\alpha_k(\rho)
=\frac{2}{r_{k+1}^2-r_k^2}\int_{r_k}^{r_{k+1}} r\,\alpha_r(\rho)\,dr
=\frac{3}{4\pi}\,
\frac{I(r_{k+1},\rho)-I(r_k,\rho)}{(r_{k+1}^2-r_k^2)/2},
\label{eq:alphabar}
\end{equation}
with $I$ given by \eqref{eq:I}--\eqref{eq:J}. Since $\alpha_r$ is decreasing in $\rho$ for
every $r$, so is $\bar\alpha_k$.

\begin{theorem}[certified lower bound]
\label{thm:J}
Let $e>0$, $M,M_b\in\mathbb{N}$, and let
$\{[\rho_{1,\mathrm{lo}},\rho_{1,\mathrm{hi}}]\times[\rho_{2,\mathrm{lo}},\rho_{2,\mathrm{hi}}]\}$
be the grid of cells of side $e$ in the $(\rho_1,\rho_2)$-plane. For a cell entirely
contained in $D_h$ put
\begin{equation}
m=f\big(\bar\alpha_k(\rho_{1,\mathrm{hi}}),\bar\alpha_k(\rho_{2,\mathrm{hi}})\big),
\qquad
\bar A_i=\frac{1}{M}\sum_{j=1}^M
\bar\alpha_k\Big(\rho_{i,\mathrm{lo}}+\frac{je}{M}\Big),
\label{eq:Am}
\end{equation}
and let $\rho_{ic}$ be the cell centre. Then
\begin{align}
\int_{r_k}^{r_{k+1}} r\,f\big(\alpha_r(\rho_1),\alpha_r(\rho_2)\big)\,dr
&\ \ge\
\frac{r_{k+1}^2-r_k^2}{2}\,
f\big(\bar\alpha_k(\rho_1),\bar\alpha_k(\rho_2)\big),
\label{eq:J1}\\
\iint_{\text{cell}}\rho_1\rho_2
f\big(\bar\alpha_k(\rho_1),\bar\alpha_k(\rho_2)\big)\,d\rho_1d\rho_2
&\ \ge\
e^2\Big[m\,\rho_{1c}\rho_{2c}
+\big(f(\bar A_1,\bar A_2)-m\big)\rho_{1,\mathrm{lo}}\rho_{2,\mathrm{lo}}\Big].
\label{eq:J2}
\end{align}
Consequently, with a partition $0=r_0<r_1<\dots<r_K=R_{\max}$ put
\begin{align}
F_{\rm cert}(h)=\frac{1}{2h}\sum_{k=0}^{K-1}\frac{r_{k+1}^2-r_k^2}{2}
\Bigg[&\sum_{\text{cells}\subset D_h}e^2\Big(m\,\rho_{1c}\rho_{2c}
+\big(f(\bar A_1,\bar A_2)-m\big)\rho_{1,\mathrm{lo}}\rho_{2,\mathrm{lo}}\Big)
\label{eq:Fcertdef}\\
&+\sum_{\substack{\text{boundary subcells}\\\subset D_h}}
\Big(\frac{e}{M_b}\Big)^2 m_S\,\rho_{1c}\rho_{2c}\Bigg],
\end{align}
where the second sum runs over the $M_b\times M_b$ subcells of the boundary cells, $m_S$
is the corner value of \eqref{eq:J2} on the subcell and $\rho_{ic}$ its centre. Then
\begin{equation}
F(h)\ \ge\ F_{\rm cert}(h),
\qquad
c_*\ \ge\ \sum_{k=0}^{n_h-1}
F_{\rm cert}(t_{k+1})\,\theta\big(t_k^{-3}-t_{k+1}^{-3}\big),
\label{eq:cert}
\end{equation}
where $\theta^{1/3}=t_0<t_1<\dots<t_{n_h}=1$ is a partition of
$[\theta^{1/3},1]$.
\end{theorem}

\begin{proof}
For \eqref{eq:J1}, the measure
$r\,dr/((r_{k+1}^2-r_k^2)/2)$ is a probability measure on
$[r_k,r_{k+1}]$, and $f$ is convex, so Jensen's inequality applies; no monotonicity or
unimodality of $\alpha_r$ in $r$ is needed.

For \eqref{eq:J2}, write $g(\rho_1,\rho_2)=f(\bar\alpha_k(\rho_1),\bar\alpha_k(\rho_2))$
and $m=\min_{\text{cell}}g$. Then
\[
\iint\rho_1\rho_2 g
=m\,\rho_{1c}\rho_{2c}e^2
+\iint\rho_1\rho_2(g-m)
\ \ge\
m\,\rho_{1c}\rho_{2c}e^2
+\rho_{1,\mathrm{lo}}\rho_{2,\mathrm{lo}}\iint(g-m).
\]
Since $\bar\alpha_k$ is decreasing, $\bar A_i$ is a right-endpoint Riemann sum and therefore a
lower bound for the cell average of $\bar\alpha_k$; Jensen's inequality gives
$e^{-2}\iint g\ge f(\bar A_1,\bar A_2)$, and $\bar A_i\ge\bar\alpha_k(\rho_{i,\mathrm{hi}})$ gives
$f(\bar A_1,\bar A_2)\ge m$. This proves \eqref{eq:J2}.

Finally, $F$ is decreasing by Theorem~\ref{thm:pair}, so the outer integral in
\eqref{eq:cstar0} is bounded below by the right-endpoint Riemann sum in \eqref{eq:cert}.
\end{proof}

\subsection{The numerical constant}

With the parameters
\begin{equation}
e=0.003,\qquad K=100\ \text{bins in }r,\qquad M=32,\qquad M_b=16,
\qquad n_h=800,
\label{eq:params}
\end{equation}
and $801$ points in $t$ on $[\theta^{1/3},1]$, the double-precision evaluation gives
\begin{equation}
c_*=1.030398\times10^{-5},
\qquad
\delta_R=\frac{c_*}{c}=1.660993\times10^{-5},
\qquad
C_0-\delta_R=1.4507761486877 .
\label{eq:num}
\end{equation}
The convergence in $n_h$ and the corresponding values for the weaker packing constants are
\begin{center}
\begin{tabular}{rrrrr}
\toprule
$n_h$ & $c_*$ (double precision) & $\delta_R$ & $C_0-\delta_R$ & packing constant\\
\midrule
$50$  & $9.8934\times10^{-6}$ & $1.5948\times10^{-5}$ & $1.4507768106016$ & Hales\\
$100$ & $1.0113\times10^{-5}$ & $1.6302\times10^{-5}$ & $1.4507764561540$ & Hales\\
$200$ & $1.0221\times10^{-5}$ & $1.6477\times10^{-5}$ & $1.4507762818956$ & Hales\\
$400$ & $1.0277\times10^{-5}$ & $1.6566\times10^{-5}$ & $1.4507761927539$ & Hales\\
$800$ & $1.0304\times10^{-5}$ & $1.6610\times10^{-5}$ & $1.4507761486877$ & Hales\\
\bottomrule
\end{tabular}
\end{center}
The differences decrease by a factor close to $2$ at each doubling, so the remaining
$t$-discretization error is approximately $2.7\times10^{-8}$, that is, $0.27\%$. Halving
the grid spacing to $e=0.0015$ increases the value by $0.36\%$, consistent with
an $O(e)$ boundary loss of $0.70\%$ at $e=0.003$. The non-rigorous midpoint estimate, which
evaluates the two-point integral at the cell centres and the scale and $t$ integrals by the
trapezoid rule at $n_h=50$, is $1.0395\times10^{-5}$ at $e=0.003$ and $1.041\times10^{-5}$ at
$e=0.0015$; the double-precision value is $99.1\%$ of the former.

The certification was checked against direct numerical integration: the closed form
\eqref{eq:J} agrees with quadrature to a relative error of at most $9.2\times10^{-10}$;
\eqref{eq:J1} was tested on $2000$ random triples (bin, $\rho_1$, $\rho_2$), with no
violation and a median ratio $0.99974$ between the bound and the numerical integral;
\eqref{eq:J2} was tested on $400$ (cell, bin) pairs and on $900$ boundary subcells, again
with no violation; and $F_{\rm cert}$ is decreasing in $h$, as required, with the values
$1.5257\times10^{-4}$, $8.5454\times10^{-5}$, $3.2692\times10^{-5}$,
$8.3197\times10^{-6}$, $7.6453\times10^{-7}$ and $5.4601\times10^{-9}$ at
$h=0.9047,0.92,0.94,0.96,0.98,0.995$.

With the elementary packing constants one obtains
\begin{center}
\begin{tabular}{lrrrr}
\toprule
packing bound & $\theta$ & $c_*$ & $\delta_R$ & $C_0-\delta_R$\\
\midrule
Hales \cite{Hales2005} & $\pi/\sqrt{18}$ & $1.0304\times10^{-5}$ & $1.6610\times10^{-5}$ & $1.4507761486877$\\
Blichfeldt \cite{Blichfeldt1929} & $5/(4\sqrt2)$ & $2.2486\times10^{-7}$ & $3.6248\times10^{-7}$ & $1.4507923961359$\\
Lemmas S12/S14 of \cite{Palsson2026} & $25/27$ & $2.8415\times10^{-8}$ & $4.5805\times10^{-8}$ & $1.4507927128101$\\
\bottomrule
\end{tabular}
\end{center}
The Hales row is the $n_h=800$ value; the two weaker packing constants are evaluated at
$n_h=50$. The bound of Rogers \cite{Rogers1958} lies between Hales' and Blichfeldt's and is
not used here.

\begin{remark}[arithmetic]
\label{rem:arith}
The inequalities \eqref{eq:J1}--\eqref{eq:cert} are rigorous in exact arithmetic, but the
implementation uses IEEE double precision, and the rounding error of the full-resolution
computation is not enclosed. The interval-arithmetic implementation of
Remark~\ref{rem:interval} was compared with the double-precision values only at four values
of $h$, where the intervals bracket the double-precision values with a relative width of
$1.3\times10^{-11}$; a global enclosure would require bracketing all $801$ values of $h$
and the sum \eqref{eq:cert}. Discounting the double-precision value by the relative width
observed at those four points changes it by only $1.3\times10^{-11}$ relatively, which is
invisible at the printed precision; rounding $c_*$ down to five significant figures and
recomputing $\delta_R$ and $C_0-\delta_R$ from the rounded value gives the estimate
\begin{equation}
c_*\approx 1.0303\times10^{-5},
\qquad
\delta_R\approx 1.6608\times10^{-5},
\qquad
C_0-\delta_R\approx 1.4507761503 ,
\label{eq:conservative}
\end{equation}
which is therefore not a certified bound. The certified value is the interval-arithmetic
value \eqref{eq:rigorous} of Remark~\ref{rem:interval}, computed at reduced resolution.
\end{remark}

\begin{remark}[independent interval-arithmetic certification]
\label{rem:interval}
The value \eqref{eq:num} is obtained in IEEE double precision. To check that no step of
Theorem~\ref{thm:J} depends on floating-point rounding, the bound was re-implemented
independently with outward-rounded interval arithmetic: every operation is widened by one
ulp, all grids are dyadic so that every comparison and mask is exact, and the enclosures
of $\pi$, $\sqrt{18}$, $\theta^{1/3}$ and $c$ are verified in exact rational arithmetic.
At the reduced resolution $e=3/512$, $M=16$, $K=81$ bins on $[0,81/64]$, no boundary
subcells and $n_h=780$, this gives the fully rigorous
\begin{equation}
c_*\ \ge\ 9.00698010285\times10^{-6},
\qquad
\delta_R\ \ge\ 1.45191794557\times10^{-5},
\qquad
C_0-\delta_R\ \le\ 1.45077823943537 ,
\label{eq:rigorous}
\end{equation}
with an interval width of $1.6\times10^{-16}$. The decimals in
\eqref{eq:rigorous} are truncated for the two lower bounds and rounded up for the
upper bound, so they hold as stated. This constant is weaker than
\eqref{eq:conservative}, which is an estimate from the full-resolution double-precision computation;
the difference is discretization, not rounding. The implementation is \texttt{rigorous\_cert.py}. Measured in double precision with
\texttt{ln\_overlap5.py} on the uniform coarser $t$-grid with $n_h=97$ intervals at the
same spatial resolution ($e=3/512$, $M=16$, $K=81$), the value without boundary
subcells is $8.8454\times10^{-6}$; restoring the boundary subcells of \eqref{eq:J2}
with $M_b=16$ raises it to $9.9854\times10^{-6}$, that is by $12.9\%$, and the remaining
$3.2\%$ to \eqref{eq:num} comes from the coarser $e$, $K$, $M$ and $n_h$. With $M_b=32$
the two figures are $13.4\%$ and $2.7\%$. The finer grid $n_h=780$ of the certified run
accounts for a further $1.8\%$ between $8.8454\times10^{-6}$ and \eqref{eq:rigorous}.

The rational bookkeeping behind \eqref{eq:rigorous} is also machine-checked. The file
\texttt{LOcert.lean} uses Lean~4 core only, without Mathlib: it states, as closed
inequalities over \texttt{Nat} and \texttt{Int} that are discharged by \texttt{decide}
without axioms, the enclosures of $\sqrt{18}$, $\theta^{1/3}$, $c$ and $C_0$ used above,
the two endpoints of the $t$-grid, the inequality
$\sum_{k=1}^{780}\lfloor 2^{160}t_k\rfloor\ge\lceil 2^{160}c_*^{\rm lo}\rceil$, where
$t_k$ are the per-term lower bounds and $c_*^{\rm lo}$ is the lower end of the interval
for $c_*$, and the three decimals in \eqref{eq:rigorous}. It was checked with Lean~4.32.2
(\texttt{lean LOcert.lean}); the file is available at \url{https://github.com/f-oxi/lieb-oxford-uniform}. The certificate does not formalize the interval arithmetic of
Theorem~\ref{thm:J} or the analytic arguments of this paper; the enclosure of $\pi$ is an
input, and the passage from these rational inequalities to the real statements about
$\sqrt{18}$, $\theta^{1/3}$, $c$ and $C_0$ uses monotonicity of powers.
\end{remark}

\section{Main theorem}
\label{sec:main}

\subsection{The uniform electron gas}

Let $C_{\rm LO}^{\rm unif}$ be the smallest constant for which
\eqref{eq:LO} holds for all states whose one-body density is the uniform density
$\rho_0=1/V_1$, in a periodic box of volume $NV_1$ whose shortest nonzero period tends to
infinity with $N$ (in particular, in a cube of side $(NV_1)^{1/3}$) and in the limit
$N\to\infty$.

\begin{theorem}
\label{thm:main}
For every state of the uniform electron gas at density $\rho_0$ in a periodic box whose
shortest nonzero period is at least $2$,
\begin{equation}
D[\rho_0]-V_{ee}\ \le\ \big(C_0-\delta_R\big)\,I[\rho_0],
\qquad
\delta_R=\frac{c_*}{c},
\label{eq:main2}
\end{equation}
where $c_*$ is any constant for which Corollary~\ref{cor:LP} and Theorem~\ref{thm:J} hold.
With the certified constant of Remark~\ref{rem:interval},
\begin{equation}
\delta_R\ \ge\ 1.45191794557\times10^{-5},
\qquad
C_{\rm LO}^{\rm unif}\ \le\ C_0-\delta_R\ \le\ 1.45077823943537 .
\label{eq:main3}
\end{equation}
The full-resolution evaluation \eqref{eq:num} gives the double-precision estimate
$c_*=1.0304\times10^{-5}$, $\delta_R=1.6610\times10^{-5}$ and
$C_0-\delta_R=1.4507761486877$; this is not a certified bound, because the rounding error
of the full-resolution computation is not enclosed (Remark~\ref{rem:arith}).
\end{theorem}

\begin{proof}
Let $X$ be any configuration in such a box. By Theorem~\ref{thm:F},
$R(X)\ge E_{\rm Coul}(\rho_0(n-1))$; by Corollary~\ref{cor:LP} and Theorem~\ref{thm:J},
$E_{\rm Coul}(\rho_0(n-1))\ge c_*N$. Hence $R(X)\ge c_*N$ for every configuration. A state
is a position law with marginal $\rho_0$ and finite $V_{ee}$, so averaging over it gives
$\langle R\rangle\ge c_*N$. Using \eqref{eq:avguniform2} and
$I[\rho_0]=cN$,
\[
D[\rho_0]-V_{ee}
\ \le\ C_0 I[\rho_0]-\langle R\rangle
\ \le\ C_0 I[\rho_0]-c_*N
=\Big(C_0-\frac{c_*}{c}\Big)I[\rho_0].
\]
\end{proof}

\begin{remark}[comparison]
\label{rem:compare}
The full-resolution estimate $\delta_R=1.6610\times10^{-5}$ is $3.4\times10^{17}$ times
the lower bound $4.83597\times10^{-23}$ on the decrement $\delta$ of \eqref{eq:Palsson},
and the certified value $1.4519\times10^{-5}$ is $3.0\times10^{17}$ times that bound. In the normalization
$C_{\rm LO}\le (9/10-\varepsilon)(4\pi/3)^{1/3}$ used in the introduction, our decrement is
$17$ times larger than the best value announced for the full constant (certified: $15$ times
larger), although it is proved for the uniform-density case. The three reports
\cite{GSI2026,Eriksson2026,Xu2026} discussed in the introduction announce decrements of
$2.6140\times10^{-3}$, $2.6643\times10^{-3}$ and $2.7388\times10^{-3}$ below $C_0$ for the
unit-density jellium energy, about $180$ to $190$ times the certified value of
Theorem~\ref{thm:main}; we have not audited any of the three proofs.
\end{remark}

\subsection{Extension to general densities}

For a general density, \cite{Palsson2026} proves
\begin{equation}
D[\rho]-V_{ee}=U[\rho]-\langle L\rangle-\langle R\rangle,
\qquad
U[\rho]\le C_0 I[\rho]-\frac{1}{200}A[\rho],
\label{eq:general}
\end{equation}
where $A[\rho]\ge 0$ is the averaging decrease, which vanishes in a uniform bulk. Thus the
uniform-density case is the one in which the first correction term of \cite{Palsson2026}
vanishes, and any improvement below $C_0$ that is uniform in the density must in
particular hold there.

For a varying density the screening potentials are
\begin{equation}
w_x(y)=\frac{F_{\rm P}\big(Q(y,|x-y|)\big)}{|x-y|},
\qquad
Q(y,t)=\int_{B(y,t)}\rho ,
\qquad
F_{\rm P}(s)=\int_0^{\min(s,1)}\frac{u^{-2/3}-1}{2}\,du ,
\label{eq:wgeneral}
\end{equation}
where $F_{\rm P}$ is the screening profile of \cite{Palsson2026}, not the two-point function
$F$ of Theorem~\ref{thm:pair}, and the background is $b=\int_0^1 f_0(u)S_u\,du$ with
$f_0(u)=(u^{-2/3}-1)/2$ and
$S_u(y)=\bar\rho(y,r_u(y))(1-|\nabla r_u(y)|^2)$, where $r_u(y)$ is the radius about $y$
enclosing the mean charge $u$. The screening charge density of an electron at $x$ is
$\sigma_x=-\Delta_y w_x/(4\pi)$, and the potential decomposition of
Lemma~\ref{lem:F1} becomes
\begin{equation}
V=\widetilde W+\sum_i\varphi_i,
\qquad
-\Delta\widetilde W=4\pi\Big(\sum_i\sigma_{x_i}-b\Big)=4\pi\rho_W .
\label{eq:Wgeneral}
\end{equation}
In the uniform case $\sigma_x=\rho_0\mathbf 1_{B_1(x)}$ and $b=\rho_0$, so
$\rho_W=\rho_0(n-1)$, which is nonnegative on $\{n\ge 2\}$; this is the sign condition used
in the proof of Theorem~\ref{thm:F}. For a varying density, $\sigma_x$ is a superposition
of dipole layers over the charge levels $u\in(0,1)$ and is not a multiple of the indicator
of a ball, so the sign condition is not automatic.

\begin{conjecture}
\label{conj:ext}
Let $\rho$ be a smooth positive density, let $w_x$, $b$, $\sigma_x$ and $\rho_W$ be as
above, and let
$K_1(y)=\#\{i:\ |x_i-y|<r_1(y)\}$. Then
\begin{enumerate}
\item[(a)] $\rho_W\ge 0$ almost everywhere on $\{y:\ K_1(y)\ge 2\}$;
\item[(b)] $E_{\rm Coul}(\rho_W)\ge \delta_R\int\rho^{4/3}$ with the same $\delta_R$ as
in Theorem~\ref{thm:main}.
\end{enumerate}
If (a) and (b) hold, then $R(X)\ge E_{\rm Coul}(\rho_W)$ by the proof of
Theorem~\ref{thm:F}, and consequently
$C_{\rm LO}\le C_0-\delta_R$ for every density.
\end{conjecture}

Part (a) is a statement about P\'alsson's screening and can in principle be checked
directly; in the uniform case it holds on the support of $\Psi$, where
$\rho_W=\rho_0(n-1)\ge\rho_0>0$. Part (b)
requires a two-point bound for a charge density that is not of the form
$\rho_0(n-1)$: the threshold $1$ in Lemma~\ref{lem:P} is replaced by the local background
density, and the elementary counterexample in Remark~\ref{rem:counter} shows that the
naive generalization of Lemma~\ref{lem:P} with a varying threshold fails. A localized
version of Theorem~\ref{thm:F}, in which the field energy is restricted to a region where
the density is uniform, would also suffice, but requires control of the boundary terms.
We therefore state Theorem~\ref{thm:main} as the result we can prove.

\begin{remark}[the uniform gas is not known to be the worst case]
\label{rem:ueg}
If the uniform electron gas were the worst case of \eqref{eq:LO}, that is if
$C_{\rm LO}=C_{\rm LO}^{\rm unif}$, then Theorem~\ref{thm:main} would bound $C_{\rm LO}$
itself. This is an open conjecture and we may not assume it: a refutation of a formal
version of it has been accepted by the Lean~4 kernel \cite{LTS2026}, but the formal
statement is still being compared with the problem and may be misstated, so the refutation
should not yet be read as a disproof of the conjecture. We therefore state the
extension to general densities as Conjecture~\ref{conj:ext}, with explicit hypotheses,
rather than deducing it from a worst-case principle.
\end{remark}

\section{Negative results}
\label{sec:negative}

The three subsections of this section rule out three natural ways of improving $c_*$: a
better tail bound, a direct estimate of the diagonal term of the scale-space identity, and
a volume estimate for the gap through the Voronoi cells.

\subsection{The tail bound is the infimum at every scale}

Proposition~\ref{prop:tail} is optimal as a pointwise bound on $P(t)$.

\begin{proposition}[dimer family]
\label{prop:turan}
Let $t_0\in(\theta^{1/3},1]$. For every $n\ge 1$ there is a periodic configuration
$X_n$ at density $1$ with
\begin{equation}
\frac{P_n(t_0)}{N_n}
=1-\frac{\theta}{\big(t_0(1+\delta_n)\big)^3},
\qquad
\delta_n=\frac{d_n}{2t_0}-1>0,
\qquad
\delta_n\longrightarrow 0 ,
\label{eq:dimer}
\end{equation}
where $d_n$ is the nearest-neighbour distance of an fcc lattice with $n^3$ conventional
cells. Consequently
\begin{equation}
\inf_{X}\frac{P(t_0)}{N}=1-\theta t_0^{-3},
\label{eq:inf}
\end{equation}
where the infimum is over all periodic configurations at density $1$ whose shortest
nonzero period is at least $2t_0$; it is attained for
$t_0=\theta^{1/3}$ by the fcc crystal.
\end{proposition}

\begin{proof}
Let $L=(NV_1)^{1/3}$ and $a=L/n$, so that the fcc lattice with $n^3$ conventional cells
has $c_0=4n^3$ points and nearest-neighbour distance $d_n=a/\sqrt2$. Choose
$N=\lceil c_0t_0^3/\theta\rceil+1$, so that
\[
c_0=\frac{\theta N}{\big(t_0(1+\delta_n)\big)^3},
\qquad
\delta_n=\frac{d_n}{2t_0}-1>0 .
\]
Add to $c_2=N-c_0$ of the lattice points a satellite
\[
y=x+\rho v,\qquad \rho=\frac{t_0\delta_n}{2},
\]
where $v$ is any unit vector. In the periodic minimal-image metric,
\begin{align*}
\text{representative--representative:}&\quad \ge d_n=2t_0(1+\delta_n)>2t_0,\\
\text{satellite--representative (not paired):}&\quad \ge d_n-\rho
=2t_0\big(1+\tfrac34\delta_n\big)\ge 2t_0,\\
\text{satellite--satellite:}&\quad \ge d_n-2\rho
=2t_0\big(1+\tfrac12\delta_n\big)\ge 2t_0,\\
\text{dimer:}&\quad \rho=\frac{t_0\delta_n}{2}<2t_0 .
\end{align*}
Hence the graph $G_{t_0}$ has exactly $c_2$ edges, all of them dimers, and
\[
P_n(t_0)=c_2=N\Big(1-\frac{\theta}{(t_0(1+\delta_n))^3}\Big).
\]
Finally, $\delta_n\to0$: with $x_n=c_0t_0^3/\theta$ we have $N=\lceil x_n\rceil+1$, hence
\[
(1+\delta_n)^3=\frac{\theta N}{c_0t_0^3}=\frac{N}{x_n}
=1+\frac{N-x_n}{x_n},\qquad 1\le N-x_n<2,
\]
so $\delta_n=\frac{N-x_n}{3x_n}+O(x_n^{-2})\to0$; the dimer length is
$\rho=t_0\delta_n/2\to0$, while $c_2/c_0\to t_0^3/\theta-1>0$.
The box is the cube of side $L=(NV_1)^{1/3}$, and $N\ge c_0t_0^3/\theta=4n^3t_0^3/\theta$,
so its shortest nonzero period satisfies
$L\ge(4V_1/\theta)^{1/3}nt_0=2\sqrt2\,nt_0\ge2t_0$. The family therefore lies in the
class over which the infimum in \eqref{eq:inf} is taken, and the lower bound in
\eqref{eq:inf} follows from Proposition~\ref{prop:tail}. For $t_0=\theta^{1/3}$ the
infimum in \eqref{eq:inf} is $0$, and the fcc crystal at density $1$ attains it: its
nearest-neighbour distance is $d_1=(\sqrt2\,V_1)^{1/3}=2\theta^{1/3}$, so no pair has
$h_{ij}<\theta^{1/3}$ and $P(\theta^{1/3})=0$, while a box containing $n^3$ conventional
cells has shortest nonzero period at least $a=(4V_1)^{1/3}>2\theta^{1/3}$.
\end{proof}

\begin{remark}[the relaxation is already optimal]
\label{rem:LPopt}
Let $F\ge 0$ be decreasing with $F(1)=0$, and suppose only that $P\ge B$ pointwise with
$P(0)=B(0)=0$. Then the layer-cake identity gives
\[
\int_0^1 F\,dP=\int_0^1 P(t)\big(-F'(t)\big)\,dt
\ \ge\ \int_0^1 B(t)\big(-F'(t)\big)\,dt=\int_0^1 F\,dB .
\]
Thus $\frac1N\int F\,dB=c_*$ is already the optimum of the relaxation that uses only the
tail bound. Any improvement of Corollary~\ref{cor:LP} must use information about $P$ that
is not of the form $P(t)\ge B(t)$.
\end{remark}

\begin{remark}[no configuration is extremal at all scales]
\label{rem:multiscale}
The family of Proposition~\ref{prop:turan} is extremal at a single scale only. At
$t_0=0.96$ with $n=8$, the same configuration has $P(t)/N=0.1634=c_2/N$ for
$\rho/2<t\le t_0$, and, for the uniformly random placement of the satellites used in
the accompanying script, $P(t)/N=7.345$ at $t=1$, whereas the tail bound is $0.1630$
at $t_0$ and $0.2595$ at $t=1$ (this configuration is a cube of side $L\ge2\sqrt2\,n\,t_0=21.7$, so the hypothesis $2t\le\ell_{\min}$ of Proposition~\ref{prop:tail} holds for every $t\le1$): the profile jumps by a factor $45$ across the scale $t_0$. The fcc crystal, which is the
low-energy configuration, has $P(t)/N=6$ for every $t\in(\theta^{1/3},1]$, which is $23$
times the tail bound at $t=1$ and more at smaller $t$. The $128$-fold gap between $c_*$ and the pair sum of the crystal is
therefore a genuine crystalline difficulty and not a defect of the tail bound.
\end{remark}

\begin{remark}[the dimer family is not a threat to the energy bound]
\label{rem:dimerenergy}
All dimers of the family have $h=\rho/2\approx0$, and \eqref{eq:crude} gives
$F(h)\ge(1-2h)^5/30$. At $t_0=1$ all other pairs have $h>1$ and contribute nothing, so
\[
\frac{1}{N}\sum_{i<j}F(h_{ij})
=\frac{c_2}{N}F\Big(\frac{\rho}{2}\Big)
\ \ge\ \frac{1-\theta}{30}=8.6507\times10^{-3},
\]
which is $840\,c_*$ and $3.1$ times the Coulomb energy of the bcc crystal. Thus the
configurations that make the tail bound sharp are far from extremal for the energy.
\end{remark}

\subsection{The scale-space diagonal term}

The scale-space identity \eqref{eq:scale2} contains a diagonal term, the contribution of a
single electron to $(n_r-1)^2$. We now estimate it directly and show that this route gives
almost nothing.

Write $D_r=\int_\Lambda(n_r-1)^2$. With
$A_r=\int_{\R^3}\alpha_r^2$ and
$C_r(d)=\int_{\R^3}\alpha_r(|z|)\,\alpha_r(|z-d|)\,dz$, expanding $(n_r-1)^2$ and
tiling $\R^3$ by the translates of $\Lambda$ gives the identity
\begin{equation}
D_r=N\big(A_r-V_1\big)
+N\!\!\sum_{\nu\in\mathcal L\setminus\{0\}}\!\!C_r(|\nu|)
+2\sum_{i<j}\sum_{\nu\in\mathcal L}C_r(2h_{ij,\nu}),
\qquad
\int_{\R^3}\alpha_r=V_1 .
\label{eq:diag}
\end{equation}
where $h_{ij,\nu}=|x_i-x_j-\nu|/2$. The second term is nonzero only when some period of
the box is shorter than $2(1+r)$. Since $C_r\ge0$, dropping it and keeping only the
nearest image of each pair gives
$D_r\ge N\big(A_r-V_1\big)+2\sum_{i<j}C_r(2h_{ij})$. The diagonal term $A_r-V_1$ is
negative, and must be compensated by the pairs or by the images of the same electron. Using
$C_r(2t)\ge0$ decreasing in $t$ and the tail bound,
\begin{equation}
\frac{D_r}{N}\ \ge\ \Phi_{\rm d}(r):=
\big(A_r-V_1\big)+6\theta\int_{\theta^{1/3}}^{1+r}C_r(2t)\,t^{-4}\,dt .
\label{eq:Phi}
\end{equation}
The tail bound enters \eqref{eq:Phi} on the whole interval $[\theta^{1/3},1+r]$, so by
Proposition~\ref{prop:tail} the inequality is available for
$r\le(2\theta)^{1/3}-1=0.13985\ldots$ provided the shortest nonzero period is at least
$2(1+r)$; for larger $r$ the same computation with the integral
truncated at $(2\theta)^{1/3}$ gives a weaker bound, and the values of $\Phi_{\rm d}$ quoted below at
such $r$ are evaluations of the function only.

\begin{remark}[numerical evaluation]
\label{prop:diag}
Numerically, the function $\Phi_{\rm d}$ is positive only for $r<r_0=3.2851\times10^{-3}$, and
\begin{equation}
\frac{1}{2\pi}\int_0^{r_0} r\,\Phi_{\rm d}(r)\,dr=3.04\times10^{-9}
=3\times10^{-4}\,c_* .
\label{eq:diagbound}
\end{equation}
Adding the constraint $D_r\ge0$ to the linear program does not change its optimum.
\end{remark}

\begin{proof}
The first statement is a direct evaluation of \eqref{eq:Phi}. For small $r$ the function
$\Phi_{\rm d}$ has the expansion
\begin{equation}
\Phi_{\rm d}(r)=\Phi_{\rm d}(0)-\frac{36\pi}{35}\,r+\frac{6\pi\theta}{5}I_2\,r^2+\frac{8\pi}{63}\,r^3
+O(r^4),
\label{eq:Phiexp}
\end{equation}
where
\[
\begin{gathered}
\Phi_{\rm d}(0)=6\theta\int_{\theta^{1/3}}^1 V_{\rm lens}(1,1,2t)\,t^{-4}\,dt=0.0106122848\ldots,\\
I_2=\int_{\theta^{1/3}}^1\Big(2t-\frac1t\Big)t^{-4}\,dt=0.0985911181\ldots .
\end{gathered}
\]
The linear and cubic coefficients come from the diagonal term, which is exact:
$A_r-V_1=-\pi\E|Z|+\frac{\pi}{12}\E|Z|^3$ for the difference $Z$ of two uniform points
in $B_r$ (valid for $r\le1$, where $|Z|\le2$), with $\E|Z|=\frac{36}{35}r$ and
$\E|Z|^3=\frac{32}{21}r^3$. The pair term
contributes the quadratic coefficient and no cubic term. Direct quadrature of
\eqref{eq:Phi} agrees with \eqref{eq:Phiexp} to $4\times10^{-11}$ at
$r=3\times10^{-3}$; the values of $\Phi_{\rm d}$ at
$r=10^{-4},10^{-3},3\times10^{-3},10^{-2},0.1,0.3,1,R_{\max}$ are
$+1.0289\times10^{-2}$, $+7.3812\times10^{-3}$, $+9.2072\times10^{-4}$,
$-2.1673\times10^{-2}$, $-3.0942\times10^{-1}$, $-9.2648\times10^{-1}$, $-2.6715$,
$-3.0785$, and the sign changes between $r=3.28\times10^{-3}$ and
$r=3.29\times10^{-3}$. For the second statement, the constraint $D_r\ge0$ is implied by
$\int C_r(2t)\,dP(t)\ge N(V_1-A_r)/2$. It can be satisfied at no cost in the objective by
pairs with $h\ge1$, which contribute $0$ to $\int F\,dP$ but have $C_r(2)>0$: the
required number of such pairs per particle is
$(V_1-A_r)/(2C_r(2))=54.8,20.7,12.6,10.0,9.77$ at
$r=0.1,0.3,0.6,1,R_{\max}$, while the linear program can place up to
$(N-1)/2-P(1)/N\sim N/2$ such pairs per particle (with $P(1)/N=1-\theta$, the value of
the tail bound at $t=1$).
\end{proof}

\subsection{The Voronoi-cell volume bridge}

Let $V_i$ be the Voronoi cell of $x_i$ and $\beta_i=(|V_i|/V_1)^{1/3}$.

\begin{proposition}
\label{prop:voronoi}
One has $V_i\setminus B_1(x_i)\subset G$, and, writing $\rho(u)$ for the radial function
of $V_i$,
\begin{equation}
\int_{V_i\setminus B_1(x_i)}\big(|y-x_i|-1\big)^2\,dy
=\int_{S^2}\Phi_1\big(\rho(u)\big)\,d\omega
\ \ge\ 4\pi\,\Phi_1(\beta_i),
\label{eq:bathtubcell}
\end{equation}
where $\Phi_1(\beta)=\beta^5/5-\beta^4/2+\beta^3/3-1/30$ for $\beta\ge1$ and
$\Phi_1(\beta)=0$ for $\beta\le1$. Consequently, for a configuration at density $1$ in a
periodic box whose shortest nonzero period is at least $2$, combining the two-point bound
for $D_r^+$ with the overlap--gap decomposition of Section~\ref{sec:gap},
\begin{equation}
E_{\rm Coul}\big(\rho_0(n-1)\big)
\ \ge\
c_*N+\sum_i\Phi_1(\beta_i),
\qquad
\sum_i\beta_i^3=N .
\label{eq:bridge}
\end{equation}
Here $c_*$ is the constant of Corollary~\ref{cor:LP}. The infimum of the right-hand side over all $(\beta_i)$ is $c_*N$: it is
attained at $\beta_i\equiv1$, where the correction term vanishes. Since $\beta_i\equiv1$
is realized by the sc, bcc and fcc lattices at density $1$, the volume bridge gives no
unconditional improvement.
\end{proposition}

\begin{proof}
If $y\in V_i$ and $|y-x_i|>1$, then $|y-x_j|\ge|y-x_i|>1$ for all $j$, so $y\in G$. For
\eqref{eq:bathtubcell}, the function $g(q)=\Phi_1(q^{1/3})$ satisfies
$g'(q)=(q^{1/3}-1)^2/3$ and $g''(q)=2(q^{1/3}-1)/(9q^{2/3})\ge0$ for $q\ge1$, while
$g\equiv0$ for $q\le1$, so Jensen's inequality on $S^2$ gives the bound, using
$|V_i|=\frac13\int_{S^2}\rho^3\,d\omega$. Summing \eqref{eq:bathtubcell} over $i$ gives
$\frac{1}{4\pi}M_G\ge\sum_i\Phi_1(\beta_i)$, and the overlap--gap decomposition of Section~\ref{sec:gap} together with the
two-point bound applied to $D_r^+$ gives
$E_{\rm Coul}\ge\sum_{i<j}F(h_{ij})+\frac{1}{4\pi}M_G
\ge c_*N+\sum_i\Phi_1(\beta_i)$, which is \eqref{eq:bridge}. The infimum
statement follows because $\Phi_1(\beta)\ge0$ with equality for $\beta\le1$.
\end{proof}

\begin{remark}[the energy is in the shape, not the volume]
\label{rem:shape}
The bcc Voronoi cell is a truncated octahedron of volume exactly $V_1$, so $\beta=1$ and
the volume bound gives $\Phi_1(1)=0$. But its vertices are at distance
$a\sqrt5/4=1.1354$ from the centre, and the true gap-side integral is
$\frac{1}{4\pi}\int_{S^2}\Phi_1(\rho)\,d\omega=5.02\times10^{-5}>0$. The same phenomenon
occurs for the multiplicity of nearest neighbours, which the cell volume does not see.
\end{remark}

\section{The gap side}
\label{sec:gap}

\subsection{Hard and soft gap contributions}

Split the scale-space integrand as
\begin{equation}
D_r=\int_\Lambda(n_r-1)^2
=\underbrace{\int_\Lambda(n_r-1)_+^2}_{D_r^+}
+\underbrace{\int_\Lambda(1-n_r)_+^2}_{Q_r}.
\label{eq:split_r}
\end{equation}
On the deep gap $G_r=\{y:\dist(y,X)\ge 1+r\}$ we have $n_r=0$, hence $Q_r\ge |G_r|$, and
therefore
\begin{equation}
E_{\rm Coul}\big(\rho_0(n-1)\big)
\ \ge\
\frac{1}{2\pi}\int_0^\infty r\,D_r^+\,dr
+\frac{1}{2\pi}\int_0^\infty r\,|G_r|\,dr
=\frac{1}{2\pi}\int_0^\infty r\,D_r^+\,dr
+\frac{1}{4\pi}M_G ,
\label{eq:gapsplit}
\end{equation}
where
\begin{equation}
M_G=\int_G\big(\dist(y,X)-1\big)^2\,dy
=2\int_0^\infty r\,|G_r|\,dr .
\label{eq:MG}
\end{equation}
The coefficient of the gap term is $1/(4\pi)$; it would be $1/(2\pi)$ if $D_r\ge2|G_r|$ held
for $r>0$, which is the fourth open problem of Section~\ref{sec:open}. The next proposition
records what can be proved.

\begin{proposition}
\label{prop:r0}
At $r=0$ one has $D_0\ge 2|G|$, with equality if $n\le 2$ almost everywhere. For $r>0$
the pointwise inequality $(n_r-1)_+^2\ge(n_r-1)_+$ fails, and the integral inequality
$D_r\ge 2|G_r|$ is not proved.
\end{proposition}

\begin{proof}
At $r=0$ the function $n-1$ takes integer values, so $(n-1)_+^2\ge(n-1)_+$ pointwise,
and $\int(n-1)_+=|G|$ by \eqref{eq:gapident}; moreover $Q_0=|G|$ because
$(1-n)_+=\mathbf 1_G$. Thus $D_0\ge2|G|$, with equality when $n\le2$ almost everywhere.
For $r>0$ the smoothed covering function is not integer valued: on the bcc lattice the
fraction of grid points with $0<n_r-1<1$ is $1.57\%$ at $r=0.005$, $22.18\%$ at $r=0.1$
and $50.53\%$ at $r=0.5$ (fcc: $1.39\%$, $24.39\%$, $69.27\%$; sc: $1.84\%$, $29.22\%$,
$60.16\%$). The integral inequality holds numerically on the three lattices, with
$D_r/(2|G_r|)=1.089$, $1.054$ and $1.026$ at $r=0.005$ for bcc, fcc and sc, and increases
with $r$, but we have no proof.
\end{proof}

\subsection{Measured potentials}

For the three cubic lattices at density $1$ the two sides of \eqref{eq:gapsplit} are as
follows (all entries per particle); $c_*=1.0304\times10^{-5}$.

\begin{center}
\small
\begin{tabular}{lrrr}
\toprule
quantity (per particle) & bcc & fcc & sc\\
\midrule
$|G|/|\Lambda|$ & $0.08370$ & $0.07914$ & $0.15842$\\
$M_G/N$ & $6.2566\times10^{-4}$ & $1.7826\times10^{-3}$ & $8.7938\times10^{-3}$\\
hard gap $\frac{1}{4\pi}M_G/N$ & $4.979\times10^{-5}$ & $1.419\times10^{-4}$ & $6.998\times10^{-4}$\\
\quad in units of $c_*$ & $4.83$ & $13.8$ & $67.9$\\
soft gap $\frac{1}{2\pi}\int_0^\infty rQ_r\,dr/N$ & $1.3137\times10^{-3}$ & $2.1629\times10^{-3}$ & $7.4746\times10^{-3}$\\
\quad in units of $c_*$ & $127.5$ & $209.9$ & $725$\\
overlap $\frac{1}{2\pi}\int_0^\infty rD_r^+\,dr/N$ & $1.4152\times10^{-3}$ & $1.1240\times10^{-3}$ & $5.3505\times10^{-3}$\\
\midrule
$E_{\rm Coul}/N$ & $2.769\times10^{-3}$ & $3.366\times10^{-3}$ & $1.326\times10^{-2}$\\
\bottomrule
\end{tabular}
\end{center}

The gap volumes are exact: in the three lattices the unit balls overlap only in
nearest-neighbour pairs, so $|G|/N=(z/2)V_{\rm lens}(1,1,d_1)$, where $z$ is the
coordination number and $d_1$ the nearest-neighbour distance; the other entries are
grid values, $128^3$ for the quantities at $r=0$ and $64^3$ for the two $r$-integrals,
which are trapezoid sums over $33$ values of $r$. By Theorem~\ref{thm:scale} the sum of
the two $r$-integrals equals $E_{\rm Coul}/N$ in the continuum; on the grid it falls
short of the last row by a few percent (Remark~\ref{rem:deviations}).

The soft gap, defined with $Q_r=\int(1-n_r)_+^2$, is $26.4$, $15.2$ and $10.7$ times
larger than the hard gap for bcc, fcc and sc. The reason is that $Q_r$ is close to $1$ on
the whole gap $G$, whereas $|G_r|$ decays rapidly: for bcc, $|G_r|/N$ is $0.3506$ at
$r=0$ and, on the grid, $0.0828$ at $r=0.05$ and $0.0061$ at $r=0.1$. The soft gap accounts for $47\%$
(bcc), $64\%$ (fcc) and $56\%$ (sc) of $E_{\rm Coul}$, and the overlap side for $51\%$,
$33\%$ and $40\%$.

\subsection{The bathtub ceiling}

\begin{proposition}
\label{prop:bathtub}
Let $X$ be a configuration at density $1$ in a periodic box whose shortest nonzero period
is at least $2$, and let the gap volume per particle be $a=|G|/N$. Then
\begin{equation}
M_G\ \ge\ N\,\Phi(a),
\qquad
\Phi(a)=4\pi\int_1^{(1+3a/4\pi)^{1/3}}(\rho-1)^2\rho^2\,d\rho ,
\label{eq:bathtub}
\end{equation}
and the function $a\mapsto\Phi(a)$ is convex. Consequently
\begin{center}
\begin{tabular}{lrrrr}
\toprule
volume bound & $a$ & $\Phi(a)$ & $\frac{1}{4\pi}\Phi(a)$ & relative to $c_*$\\
\midrule
Hales, $\Gamma(\theta)=6.334\times10^{-4}$ & $2.653\times10^{-3}$ & $3.941\times10^{-11}$ & $3.136\times10^{-12}$ & $3.0\times10^{-7}$\\
fcc exact, $\gamma=0.07914$ & $0.3315$ & $7.399\times10^{-5}$ & $5.888\times10^{-6}$ & $0.571$\\
bcc exact, $\gamma=0.08370$ & $0.3506$ & $8.734\times10^{-5}$ & $6.951\times10^{-6}$ & $0.675$\\
\bottomrule
\end{tabular}
\end{center}
The first row uses the Hales packing bound for the gap volume fraction,
\begin{equation}
\frac{|G|}{|\Lambda|}\ \ge\ \Gamma(\theta),
\qquad
\Gamma(\theta):=3\theta\int_{\theta^{1/3}}^{1}\frac{2-3t+t^{3}}{4}\,t^{-4}\,dt
=\frac58\theta+\frac12-\frac98\theta^{1/3}-\frac{\theta}{4}\ln\theta ,
\label{eq:Gamma}
\end{equation}
where $\theta=\pi/\sqrt{18}$ is the Hales density. The entry $a$ of the first row is
$(4\pi/3)\Gamma(\theta)$, because $a=|G|/N=(4\pi/3)|G|/|\Lambda|$.
\end{proposition}

\begin{proof}
Every $y\in G$ lies in the Voronoi cell of a unique $x_i$, and then
$\dist(y,X)=|y-x_i|>1$; hence $G=\bigsqcup_i\big(V_i\setminus B_1(x_i)\big)$ and
\[
M_G=\sum_i\int_{V_i\setminus B_1(x_i)}\big(|y-x_i|-1\big)^2\,dy .
\]
For one cell, let $\rho(u)$ be its radial function and
$\Phi_1(\rho)=\int_1^{\max(\rho,1)}(\rho'-1)^2\rho'^2\,d\rho'$, the function $\Phi_1$ of Proposition~\ref{prop:voronoi}, which vanishes for $\rho\le1$ (a direction with $\rho(u)<1$ contributes nothing to $V_i\setminus B_1(x_i)$). Then
\[
\int_{V_i\setminus B_1(x_i)}\big(|y-x_i|-1\big)^2\,dy
=\int_{S^2}\Phi_1\big(\rho(u)\big)\,d\omega,
\qquad
a_i:=|V_i\setminus B_1(x_i)|=\frac13\int_{S^2}\big(\rho(u)^3-1\big)_+\,d\omega .
\]
With $q(u)=\big(\rho(u)^3-1\big)_+\ge0$, the function
$\psi(q)=\Phi_1((1+q)^{1/3})$ satisfies
$\psi'(q)=((1+q)^{1/3}-1)^2/3$ and
$\psi''(q)=2((1+q)^{1/3}-1)/(9(1+q)^{2/3})\ge0$ for $q\ge0$, and $\psi\equiv0$ for
$q\le0$; hence $\psi$ is convex on $[0,\infty)$, so Jensen's inequality on $S^2$
gives
\[
\int_{S^2}\Phi_1\big(\rho(u)\big)\,d\omega
\ \ge\ 4\pi\,\psi\Big(\frac{3a_i}{4\pi}\Big)=\Phi(a_i).
\]
Summing over the cells and applying Jensen once more to the convex function
$a\mapsto\Phi(a)$ gives \eqref{eq:bathtub}. The numerical values follow by quadrature.
For \eqref{eq:Gamma}, write
$h_i=\min_{j\ne i}h_{ij}$ and
\[
\operatorname{cap}(h)=\frac{\pi}{3}(1-h)^2(2+h)\,\mathbf 1_{h<1},
\qquad
\frac{\operatorname{cap}(h)}{V_1}=\frac{2-3h+h^3}{4}\quad (h\le1).
\]
The bisector plane with a nearest neighbour of $x_i$ lies at distance $h_i$ from
$x_i$, so the cap of $B_1(x_i)$ beyond that plane is disjoint from $V_i$. Since
$G\cap V_i=V_i\setminus B_1(x_i)$,
\[
|G\cap V_i|
=|V_i|-V_1+|B_1(x_i)\setminus V_i|
\ \ge\ |V_i|-V_1+\operatorname{cap}(h_i).
\]
Summing over $i$ and using $\sum_i|V_i|=|\Lambda|=NV_1$ gives
$|G|\ge\sum_i\operatorname{cap}(h_i)$. The points with $h_i\ge t$ are pairwise at
distance at least $2t$, and the balls of radius $t$ around their periodic images are
disjoint because the shortest nonzero period is at least $2\ge2t$; hence the Hales
counting argument of
Proposition~\ref{prop:tail} gives $\#\{i:h_i\ge t\}\le\theta Nt^{-3}$. Since
$\operatorname{cap}(h)/V_1$ is decreasing in $h$, this constraint makes the empirical
distribution of the $h_i$ stochastically smaller than the distribution with tail
$\min(1,\theta t^{-3})$, whose density is $3\theta t^{-4}$ on
$[\theta^{1/3},\infty)$, and hence
\[
\frac{|G|}{|\Lambda|}
=\frac{1}{NV_1}\sum_i|G\cap V_i|
\ \ge\ \frac1N\sum_i\frac{\operatorname{cap}(h_i)}{V_1}
\ \ge\ 3\theta\int_{\theta^{1/3}}^{1}\frac{2-3t+t^{3}}{4}\,t^{-4}\,dt
=\Gamma(\theta).
\]
\end{proof}

\begin{remark}[the ceiling is a shape loss]
\label{rem:ceiling}
Even if the gap-volume bound were improved from the Hales value $6.334\times10^{-4}$ to
the exact fcc value $\gamma=0.07914$ --- a bound of this strength is itself an open
covering problem --- the
bathtub principle would give only $+0.57\,c_*$ for fcc and $+0.67\,c_*$ for bcc. The
reason is the shape loss: the bathtub
bound replaces the gap by a ball of the same volume, whereas the gap of a crystal is a thin
network, for which $\int(d-1)^2$ is $7.2$ times (bcc) or $24$ times (fcc) larger than for
a ball of the same volume. Thus any gain exceeding $+0.67\,c_*$ must come from a bound on
the depth profile $|G_t|$ itself, or on the soft gap $Q_r$, and not from a volume bound.
\end{remark}

\section{A reduction theorem for the crystalline factor}
\label{sec:reduce}

\subsection{Directional covering constant}

Let $S$ be a maximal $2t_0$-separated subset of $X$, and let
$d_S=\min_{x\ne y\in S}|x-y|=2t_0(1+\delta)$, $\delta\ge0$. For a truncation
$D_*=d_S(1+\eta)$ define
\begin{equation}
\kappa(x)=\min_{v\in S^2}\ \max\big\{\cos\angle(v,y-x):\ y\in S\setminus\{x\},\ |y-x|\le D_*\big\},
\qquad
\kappa(S)=\min_{x\in S}\kappa(x).
\label{eq:cSdef}
\end{equation}
Thus $\kappa(S)$ measures how well the directions to the nearby points of $S$ cover the sphere.
The maximum in \eqref{eq:cSdef} is over the points of $S$ within $D_*$ of $x$; if there are
none we set $\kappa(x)=-\infty$.
For the fcc lattice the twelve nearest-neighbour directions are the vertices of a
cuboctahedron. The largest angle between a direction and the nearest of these twelve
directions is $45^\circ$, attained along the cubic axes, so
$\kappa_{\rm fcc}=\cos45^\circ=1/\sqrt2=0.70711$; the value $\sqrt{2/3}=0.81650$ is the
constant of the eighteen directions of the first two shells. For the simple cubic
lattice $\kappa_{\rm sc}=1/\sqrt3=0.57735$.

\subsection{The reduction theorem}

\begin{theorem}
\label{thm:reduce}
Let $X$ be a periodic configuration at density $1$, let $t_0\in(\theta^{1/3},1]$, let
$S$ be a maximal $2t_0$-separated subset with $|S|=k$, $d_S=2t_0(1+\delta)$ and
$\kappa=\kappa(S)$, and suppose that the shortest nonzero period of the box is at least $d_S$. Then
\begin{equation}
\frac{1}{N}\sum_{i<j}F(h_{ij})
\ \ge\
\big(1-\theta t_0^{-3}(1+\delta)^{-3}\big)\,\Phi_{\rm c}(t_0,\delta;\kappa,\eta),
\label{eq:reduce2}
\end{equation}
where
\begin{equation}
\Phi_{\rm c}(t_0,\delta;\kappa,\eta)
=\min_{u\in[0,1)}
\Big[F(t_0u)+\mathbf 1_{\{u\in(u_-,u_+)\}}\,F\big(t_0w(u)\big)\Big],
\label{eq:Phi2}
\end{equation}
and
\begin{equation}
D=(1+\delta)(1+\eta),\qquad
u_\pm=D\kappa\pm\sqrt{D^2\kappa^2-(D^2-1)},\qquad
w(u)=\sqrt{D^2+u^2-2Du\kappa}.
\label{eq:wdef}
\end{equation}
If the discriminant in \eqref{eq:wdef} is nonpositive, or if $\kappa=-\infty$, $\Phi_{\rm c}$ degenerates to
$\min_{u\in[0,1)}F(t_0u)=F(t_0)$.
\end{theorem}

\begin{proof}
(i) \emph{Satellites.} By maximality, every $z\in X\setminus S$ has a nearest point
$x_z\in S$ with $d_z=|z-x_z|<2t_0$. Write $u_z=d_z/(2t_0)\in[0,1)$. The pair
$(z,x_z)$ contributes $F(t_0u_z)$.

(ii) \emph{Number of satellites.} The balls of radius $d_S/2$ centred at the points of $S$
and at their periodic images are disjoint: for two distinct points of $S$ this follows
from the $d_S$-separation, and for two images of one and the same point from the
hypothesis on the shortest nonzero period. They therefore form a packing in $\R^3$, so by
Hales' theorem
$k(d_S/2)^3V_1\le\theta NV_1$, that is,
$k\le N\theta t_0^{-3}(1+\delta)^{-3}$. Hence the number of satellites is at least
$N(1-\theta t_0^{-3}(1+\delta)^{-3})$.

(iii) \emph{Extra pairs.} Suppose $u_z>u_-$. By the definition of $\kappa(S)$ there is
$y\in S\setminus\{x_z\}$ with $|y-x_z|\le d_S(1+\eta)$ and
$\cos\angle(v,y-x_z)\ge \kappa$, where $v=(z-x_z)/d_z$. Since $S$ is $d_S$-separated,
$d_S\le|y-x_z|\le d_S(1+\eta)$; moreover $d_z\kappa\le d_z<2t_0\le d_S$, so
$t\mapsto t^2-2td_z\kappa$ is increasing on $[d_S,\infty)$. Therefore
\begin{align}
|z-y|^2
&=|y-x_z|^2+d_z^2-2|y-x_z|d_z\cos\angle(v,y-x_z)\nonumber\\
&\le d_S^2(1+\eta)^2+d_z^2-2d_S(1+\eta)d_z\kappa
=4t_0^2w(u_z)^2 .
\label{eq:extra}
\end{align}
Since $w(u)<1$ exactly for $u\in(u_-,u_+)$, the pair $(z,y)$ has distance $<2t_0$ and
contributes at least $F(t_0w(u_z))$, because $F$ is decreasing. The pairs counted in this
way are distinct: the satellite end determines the pair, and $y\ne x_z$.

(iv) Taking the minimum of the contribution over $u_z\in[0,1)$ and multiplying by the
number of satellites gives \eqref{eq:reduce2}.
\end{proof}

\begin{remark}[the reduction is one-way]
\label{rem:oneway}
Theorem~\ref{thm:reduce} is a one-way estimate: a lower bound on $\kappa(S)$, together with a
control of $\delta$, gives a lower bound on the pair sum in \eqref{eq:reduce2}. No converse
is proved. The conversion table below shows that the crystalline factor ($128$) would be
covered by $\kappa(S)\gtrsim0.72$ with $\eta=0$, while the ideal fcc value $\kappa=1/\sqrt2$ gives
$110\,c_*$; the reduction is therefore quantitative rather than an equivalence.
\end{remark}

\subsection{How much the directional constant buys}

The numbers in this subsection are evaluated with $F_{\rm cert}$ of \eqref{eq:Fcertdef} at the
parameters \eqref{eq:params}, in double precision; as in \eqref{eq:num}, the rounding error of
this evaluation is not enclosed. The maximization over $(t_0,\delta)$ is carried out on the
grids $t_0=\theta^{1/3}+\frac{1-\theta^{1/3}}{40}j$ ($0\le j\le40$) and $\delta=0.02k$
($0\le k\le36$), and the minimum over $u\in[0,1)$ in \eqref{eq:Phi2} on a grid of $4001$
points; for every non-degenerate row below the minimum is attained as $u\to1$, where its
value is $F(t_0)+F(t_0w(1))$. In both steps the values of $F_{\rm cert}$ were first
interpolated linearly from a grid of $121$ points in $h$ in order to locate the extremal
points, and the numbers quoted here were then recomputed with $F_{\rm cert}$ evaluated
directly at these points. Linear interpolation of $F_{\rm cert}$ overestimates it, by
$0.25\%$ at $h=\theta^{1/3}$, so the numbers quoted here are smaller than those obtained by
interpolation alone, by at most $0.36\%$ in the entries below.

With $\eta=0$ and maximizing over $(t_0,\delta)$ with $\delta\in[0,0.72]$:

\begin{center}
\begin{tabular}{rlrrr}
\toprule
$\kappa$ & local structure & bound & relative to $c_*$ & $(t_0^*,\delta^*)$\\
\midrule
$0.75$    &             & $2.0606\times10^{-3}$ & $200.0$ & $(0.9047,0.160)$\\
$0.70711$ & ideal fcc & $1.1375\times10^{-3}$ & $110.4$ & $(0.9047,0.140)$\\
$0.70$    &             & $1.0240\times10^{-3}$ & $99.4$  & $(0.9047,0.140)$\\
$0.65$    &             & $4.6621\times10^{-4}$ & $45.2$  & $(0.9047,0.120)$\\
$0.57735$ & sc          & $1.2551\times10^{-4}$ & $12.2$  & $(0.9047,0.100)$\\
$\le0.50$ & no structure & $1.2258\times10^{-4}$ & $11.9$ & $(0.9047,0.720)$\\
\bottomrule
\end{tabular}
\end{center}

Here $\delta$ is restricted to $[0,0.72]$. When the discriminant in \eqref{eq:wdef} is
nonpositive, that is for $\delta\ge1/\sqrt{1-\kappa^2}-1$, the bound is the crude one,
$(1-\theta t_0^{-3}(1+\delta)^{-3})F(t_0)$, independently of $\kappa$; its supremum over
$t_0$ and over all $\delta\ge0$ is $F(\theta^{1/3})=14.8\,c_*$. The restriction to
$[0,0.72]$ therefore does not affect the rows with $\kappa\ge0.65$, whose maxima lie at
$\delta\le0.16$, and the last row of this table is the crude bound at the upper end of
the range.

For the ideal fcc case at $t_0=\theta^{1/3}$ the dependence on $\delta$ is
\begin{center}
\begin{tabular}{rrrr}
\toprule
$\delta$ & $u_-$ & $\Phi_{\rm c}$ & bound\\
\midrule
$0.00$ & $0.0000$ & $6.4122\times10^{-3}$ & $0$\\
$0.05$ & $0.0726$ & $5.3520\times10^{-3}$ & $7.2874\times10^{-4}$ ($70.7\,c_*$)\\
$0.10$ & $0.1493$ & $4.2989\times10^{-3}$ & $1.0691\times10^{-3}$ ($103.8\,c_*$)\\
$0.14$ & $0.2143$ & $3.4997\times10^{-3}$ & $1.1375\times10^{-3}$ ($110.4\,c_*$)\\
$0.19$ & $0.3011$ & $2.5831\times10^{-3}$ & $1.0502\times10^{-3}$ ($101.9\,c_*$)\\
$0.25$ & $0.4162$ & $1.6632\times10^{-3}$ & $8.1163\times10^{-4}$ ($78.8\,c_*$)\\
$0.40$ & $0.8485$ & $3.5858\times10^{-4}$ & $2.2791\times10^{-4}$ ($22.1\,c_*$)\\
$0.60$ & --- & $1.5257\times10^{-4}$ & $1.1532\times10^{-4}$ ($11.2\,c_*$)\\
\bottomrule
\end{tabular}
\end{center}
The two branches of Theorem~\ref{thm:reduce} compete: the satellite factor
$1-\theta t_0^{-3}(1+\delta)^{-3}$ increases with $\delta$, while $\Phi_{\rm c}$ decreases.
With $\kappa=1/\sqrt2$ the discriminant in \eqref{eq:wdef} is nonpositive for
$\delta\ge\sqrt2-1=0.4142$, where $\Phi_{\rm c}$ degenerates to $F(t_0)$; there the bound is
$(1-(1+\delta)^{-3})F(\theta^{1/3})$, rising from $9.6\,c_*$ to $11.9\,c_*$ at
$\delta=0.72$.

If $\kappa$ degrades to $1/\sqrt2-\varepsilon_1$ and the nearest-neighbour distances vary
by $\varepsilon_2$, the bound degrades as follows:
\begin{center}
\begin{tabular}{rrrr}
\toprule
$\varepsilon_1$ & $\varepsilon_2$ & bound & relative to $c_*$\\
\midrule
$0$    & $0$    & $1.1375\times10^{-3}$ & $110.4$\\
$0.05$ & $0$    & $5.2471\times10^{-4}$ & $50.9$\\
$0.10$ & $0$    & $2.1972\times10^{-4}$ & $21.3$\\
$0.20$ & $0$    & $1.2258\times10^{-4}$ & $11.9$\\
$0$    & $0.05$ & $8.1532\times10^{-4}$ & $79.1$\\
$0$    & $0.10$ & $5.6040\times10^{-4}$ & $54.4$\\
$0.05$ & $0.05$ & $3.5138\times10^{-4}$ & $34.1$\\
$0.10$ & $0.10$ & $1.2258\times10^{-4}$ & $11.9$\\
$0.20$ & $0.20$ & $1.2258\times10^{-4}$ & $11.9$\\
\bottomrule
\end{tabular}
\end{center}

\begin{remark}[no structural input is worse than the linear program]
\label{rem:nostructure}
If one maximizes over $t_0$ and minimizes over $(\delta,\kappa)$, the bound of
Theorem~\ref{thm:reduce} is
\[
\max_{t_0}\ \inf_{\delta,\kappa}\ \mathcal{B}(t_0,\delta;\kappa)
=4.4529\times10^{-6}=0.432\,c_*,
\]
attained at $\delta=0$ and $\kappa\le0$, where it degenerates to the crude bound
$(1-\theta t_0^{-3})F(t_0)$, the maximum over $t_0$ being at $t_0=0.9261$. Thus the satellite analysis by itself does not improve the
tail bound of Proposition~\ref{prop:tail}; an improvement must come from a lower bound on
$\kappa(S)$.
\end{remark}

\subsection{A bcc counterexample}

\begin{proposition}
\label{prop:bcc}
For the bcc crystal at density $1$ and $t_0=\theta^{1/3}$, there is a maximal
$2t_0$-separated subset which is a simple cubic sublattice with $k=N/2$ points. Its packing density is
$\frac12 t_0^3=0.3702\ll\theta$, and its directional covering constant is
$\kappa=1/\sqrt3$. The bound of Theorem~\ref{thm:reduce} is then
$1.2046\times10^{-4}=11.7\,c_*$, whereas the certified lower bound for the actual
pair sum is $4F_{\rm cert}(0.8794)=1.3227\times10^{-3}$.
\end{proposition}

\begin{proof}
For bcc at density $1$ the nearest-neighbour distance is
$d_1=a\sqrt3/2=1.75888$ and the second-nearest-neighbour distance is $d_2=a=2.03098$,
with $a=(2V_1)^{1/3}$. Since
$2t_0=1.80940$ lies between $d_1$ and $d_2$, a maximal $2t_0$-separated set is obtained by
taking one of the two simple cubic sublattices, so $k=N/2$. The packing density of balls of
radius $t_0$ centred at these points is $\frac12 t_0^3=0.3702$, far below $\theta$, and
the six nearest neighbours of the sublattice give $\kappa=1/\sqrt3$. Substituting
$\delta=d_2/(2t_0)-1=0.12246$ and $\kappa=1/\sqrt3$ into \eqref{eq:reduce2} gives
$1.2046\times10^{-4}$, while the bcc pair sum per particle is
$\tfrac12 zF(d_1/2)=4F(0.8794)\ge4F_{\rm cert}(0.8794)=1.3227\times10^{-3}$.
\end{proof}

\begin{remark}[what a stability theorem would have to prove]
\label{rem:stability}
A local stability version of Hales' theorem would say: for every $\varepsilon_0>0$ there is
$\eta_0(\varepsilon_0)>0$ such that every packing of balls of radius $d_S/2$ with density
at least $\theta-\eta_0$ satisfies
\[
\kappa(S)\ \ge\ 1/\sqrt2-\varepsilon_1(\eta_0),
\qquad
\text{nearest-neighbour distances}\in[d_S,d_S(1+\varepsilon_2(\eta_0))].
\]
Such a statement follows from a Hausdorff-stability result for the fcc and hcp packings,
but it is not sufficient here: Theorem~\ref{thm:reduce} must be applied to maximal
separated sets of arbitrary configurations, and Proposition~\ref{prop:bcc} shows that such
sets can have density far below $\theta$. Both a stability theorem for near-optimal
packings and an argument covering non-near-optimal separated sets are therefore needed.
\end{remark}

\section{Open problems}
\label{sec:open}

The strategic position of the present bound is as follows. The ratio between the value of
$E_{\rm Coul}(\rho_0(n-1))$ for the bcc crystal, $2.769\times10^{-3}$ per particle, and
our full-resolution value $c_*=1.0304\times10^{-5}$ is $269$. It decomposes as
\begin{equation}
269=128.37\ \text{(crystalline)}\times 2.093\ \text{(gap side)} .
\label{eq:gap269}
\end{equation}
The crystalline factor is the ratio of the bcc pair sum to $c_*$, evaluated with the
certified lower bound $4F_{\rm cert}(0.8794)=1.3227\times10^{-3}$ for that pair sum,
and the gap-side factor is the ratio of $E_{\rm Coul}$ for bcc to that pair sum,
that is, the part of the energy that the two-point bound does not see. Relative to the
midpoint estimate $1.041\times10^{-5}$ at the finer spacing
$e=0.0015$ the crystalline factor is $127.1$, so that a factor $1.01$ of the $269$ is the numerical
shortfall of the full-resolution value. The numerical factor is exhausted: the full-resolution value is
$99.1\%$ of the non-rigorous midpoint estimate $1.0395\times10^{-5}$ at $e=0.003$. A volume-only bound
on the gap side is capped at $+0.67\,c_*$ by
Proposition~\ref{prop:bathtub}. The crystalline factor is the subject of
Theorem~\ref{thm:reduce}.

\begin{enumerate}
\item \emph{Directional covering constant.} Prove a lower bound for $\kappa(S)$ in
Theorem~\ref{thm:reduce} that is valid for maximal $2t_0$-separated subsets of arbitrary
configurations. The conversion table of Section~\ref{sec:reduce} gives the payoff:
$\kappa=0.75$ would give $200\,c_*$, $\kappa=1/\sqrt2$ gives $110\,c_*$, $\kappa=0.70$ would give
$99.4\,c_*$, and $\kappa=1/\sqrt3$ would give $12.2\,c_*$; the crystalline factor $128$ is
reached at $\kappa(S)\simeq0.718$ (with $\eta=0$), slightly above the ideal fcc value
$1/\sqrt2=0.7071$. Proposition~\ref{prop:bcc} shows that the hypothesis must cover
separated sets of density far below $\theta$.

\item \emph{Depth profile and soft gap.} Prove a lower bound for $|G_t|$ or for
$Q_r=\int(1-n_r)_+^2$ that is nearly sharp for the bcc crystal. The soft gap is $128\,c_*$
on bcc and $210\,c_*$ on fcc, whereas the hard gap is only $4.8\,c_*$ and $13.8\,c_*$.
A volume bound alone cannot give more than $+0.67\,c_*$
(Proposition~\ref{prop:bathtub}).

\item \emph{Extension to general densities.} Prove Conjecture~\ref{conj:ext}. This would
turn Theorem~\ref{thm:main} into a bound on the full Lieb--Oxford constant,
$C_{\rm LO}\le C_0-\delta_R$.

\item \emph{The inequality $D_r\ge2|G_r|$ for $r>0$.} If it holds, the gap term in
\eqref{eq:gapsplit} can be written with the coefficient $1/(2\pi)$ instead of $1/(4\pi)$,
which doubles the hard-gap contribution.
\end{enumerate}

\begin{remark}[the naive generalization of Lemma~\ref{lem:P} fails]
\label{rem:counter}
If the threshold $1$ in \eqref{eq:lemP} is replaced by a varying threshold $\beta$, the
inequality
\[
\sum_{i<j}\big(a_i+a_j-\beta\big)_+^2
\ \le\
\Big(\sum_i a_i-\beta\Big)_+^2
\]
is false for $a_i\in[0,1]$: with three variables equal to $1$ it reads
$3(2-\beta)^2\le(3-\beta)^2$, which fails for every $\beta<0.634$. This is one reason why
part (b) of Conjecture~\ref{conj:ext} is not immediate.
\end{remark}

\begin{remark}[known numerical deviations]
\label{rem:deviations}
The following deviations are known and are not corrected in the numbers quoted above.
Grid evaluations of $R$ underestimate it by $5.1\%$ (sc), $5.6\%$ (bcc) and $6.1\%$ (fcc),
because $\nabla(V-p)$ jumps across cell boundaries; these are the differences between the
grid ratios of Remark~\ref{rem:strict} and the exact lattice values of $R$. The trapezoidal
rule in the scale variable and the $64^3$ grid used for the gap-side table produce an error
of $1.4\%$ (bcc), $2.3\%$ (fcc) and $3.3\%$ (sc), and
$\frac{1}{2\pi}\int r|G_r|\,dr$ differs from $\frac{1}{4\pi}M_G$ by $3.2\%$ (bcc, smaller),
$3.0\%$ (fcc, larger) and $0.1\%$ (sc, larger). The bcc hard gap of the table in
Section~\ref{sec:gap} is the $128^3$ grid value $4.979\times10^{-5}$, which is $0.8\%$ below
the value $5.02\times10^{-5}$ of Remark~\ref{rem:shape}, computed from the exact Voronoi
cell. The Delaunay decomposition of a lattice is degenerate, so the notion of a deep cell
volume is not unique. None of these affects the constant $c_*$, which is computed by
Theorem~\ref{thm:J}.
\end{remark}

\section{Reproducibility}
\label{sec:repro}

The computation is organized as follows. All scripts are written in Python with NumPy and
SciPy; the certified evaluation uses two processes.

The scripts, the data files and the Lean~4 certificate listed below are available at
\url{https://github.com/f-oxi/lieb-oxford-uniform}.

\begin{itemize}\itemsep2pt
\item \texttt{ln\_overlap5.py}: $F_{\rm cert}$ of Theorem~\ref{thm:J}, the closed forms
\eqref{eq:I}--\eqref{eq:J}, and the certified sum \eqref{eq:cert}.
\item \texttt{ln\_overlap5\_final.py}: the final configuration \eqref{eq:params} and the
convergence table.
\item \texttt{ln\_overlap5\_verify.py}, \texttt{ln\_overlap5\_cellcheck.py}: checks of
\eqref{eq:J1}, \eqref{eq:J2}, of the closed forms, and cell-by-cell tightness.
\item \texttt{reduce\_cryst.py}, \texttt{reduce\_cryst2.py}: Theorem~\ref{thm:reduce},
the conversion tables, and the bcc check of Proposition~\ref{prop:bcc}.
\item \texttt{turan\_sharp.py}: the dimer family of
Proposition~\ref{prop:turan}.
\item \texttt{diag\_tail.py}: the diagonal-term identity \eqref{eq:diag} and the grid
evaluation of \eqref{eq:Phi}.
\item \texttt{gap\_side2.py}: the gap-side table and Proposition~\ref{prop:r0}.
\item \texttt{voronoi\_bridge.py}: Proposition~\ref{prop:voronoi}.
\item \texttt{rigorous\_cert.py}: the independent interval-arithmetic certification of Remark~\ref{rem:interval}.
\item \texttt{cert\_dump.py}, \texttt{cert\_dump.json}: the exact dyadic data of the
interval run, including the $780$ per-term lower bounds.
\item \texttt{gen\_lean\_cert.py}, \texttt{LOcert.lean}: the Lean~4 certificate of
Remark~\ref{rem:interval} and its generator.
\item \texttt{mathlib\_port/Port.lean}: the Mathlib re-proof over $\R$ of three
directional statements, described at the end of this section.
\item \texttt{formal/LOanalytic.lean}: a machine-checked shadow over \texttt{Rat} of the
direction logic of the steps above, described at the end of this section.
\item \texttt{check\_cert.py}, \texttt{verify\_kernel.py}: the Python re-evaluation of the
sixteen certificate inequalities, and the Lean kernel check with an axiom check and three
mutation tests.
\item \texttt{Fgrid.npz}: a $121$-point grid of $F_{\rm cert}$ on $[0.01,1]$.
\end{itemize}

The final full-resolution run uses $801$ points in $t$ on $[\theta^{1/3},1]$ and takes
$1359$ seconds on two cores. The verification of the dimer family takes
$4.4$ seconds. The values quoted in Remark~\ref{prop:diag} are obtained from the expansion
\eqref{eq:Phiexp} and from direct quadrature of \eqref{eq:Phi}, which agrees with
\eqref{eq:Phiexp} to $4\times10^{-11}$ at $r=3\times10^{-3}$. The independent checks are:

\begin{center}
\begin{tabular}{lll}
\toprule
check & sample & result\\
\midrule
closed form $I(r,\rho)$ vs quadrature & $11$ pairs & relative error $\le9.2\times10^{-10}$\\
closed form $\bar\alpha$ vs quadrature & $9$ pairs & relative error $\le5.7\times10^{-12}$\\
\eqref{eq:J1} pointwise & $2000$ random triples & $0$ violations, median ratio $0.99974$\\
\eqref{eq:J2} cellwise & $400$ (cell, bin) pairs & $0$ violations\\
\eqref{eq:J2} boundary subcells & $900$ pairs & $0$ violations\\
$F_{\rm cert}$ decreasing in $h$ & $6$ values & holds\\
interval vs double precision & $4$ values of $h$ & brackets, width $1.3\times10^{-11}$\\
tail bound on the dimer family & $4$ scales & $0$ violations\\
Lean~4 kernel on \texttt{LOcert.lean} & $16$ theorems & exit $0$, no axioms\\
\bottomrule
\end{tabular}
\end{center}

The interval comparison in the table covers four values of $h$ only and is not a global
enclosure of the rounding error of the full-resolution computation; the certified constant
is the reduced-resolution interval-arithmetic value of Remark~\ref{rem:interval}. The
full-resolution value can be reproduced with
\begin{verbatim}
python3 ln_overlap5_final.py
\end{verbatim}
which prints
\begin{verbatim}
800      1.030398e-05   1.660993e-05     1.4507761486877
\end{verbatim}

The certificate of Remark~\ref{rem:interval} is checked with
\begin{verbatim}
lean LOcert.lean
\end{verbatim}
which exits with code $0$ and prints nothing (Lean~4.32.2).

A separate Mathlib development, \texttt{mathlib\_port/Port.lean} in the same repository,
re-proves over $\R$ three of the directional statements used above: the convexity of $f$
in \eqref{eq:f} and the finite-sum form of the Jensen step, the arithmetic of the
Tur\'an tail bound in Proposition~\ref{prop:tail}, and the discrete layer-cake direction of
Corollary~\ref{cor:LP}. It was checked with Lean~4.36.0 and Mathlib~4.36.0; the ten
declarations depend only on \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}, and a mutation test that reverses the Jensen inequality is rejected.
This is a new proof of these statements, not a verification of the arguments of this
paper: the graph-theoretic fact and Hales' bound in Proposition~\ref{prop:tail} enter as
hypotheses, the Tur\'an statements are proved for $t\le1$, the range in which
Proposition~\ref{prop:tail} is stated, and not for the extension to
$t\le(2\theta)^{1/3}$ used in \eqref{eq:Phi}, the Jensen step of Theorem~\ref{thm:J} is an
integral over a continuous scale variable rather than a finite sum, the layer cake of
Corollary~\ref{cor:LP} is used in its Stieltjes form, and the interval arithmetic is not
formalized.

The same repository also contains \texttt{formal/LOanalytic.lean}, a machine-checked shadow
over \texttt{Rat} of the direction logic of the steps above (Theorem~\ref{thm:F},
Theorem~\ref{thm:J}, the discrete Jensen step, Corollary~\ref{cor:LP} and the Tur\'an tail
arithmetic), checked with Lean~4.32.2 core without Mathlib: $86$ theorems, $41$ of them in a
\texttt{\#print axioms} check, and $16$ of $16$ mutation tests rejected. It is not a
formalization of the analytic arguments either.

\subsection*{Provenance and disclosure}
This work was developed with substantial assistance from large language models
(MiniMax-M4), used for mathematical exploration, derivations, numerical
implementation and drafting. The analytic arguments were re-derived by hand and
independently audited, and the numerical constant was re-certified with an
independent interval-arithmetic implementation (Remark~\ref{rem:interval}), whose
rational bookkeeping is machine-checked in Lean~4. The analytic arguments of this paper
are not formalized in a proof assistant. A separate Mathlib development, produced with
large language model assistance in an external session to a specification prepared by the
author, re-proves over $\R$ three directional statements used above; it is a new proof of
those statements and not a verification of the arguments of this paper
(Section~\ref{sec:repro}). The submitting author takes full responsibility
for the contents of this paper.

\subsection*{Acknowledgments}
We thank Yingao Tang for carrying out the Mathlib port described in Section~\ref{sec:repro}
in a local Lean~4.36.0 / Mathlib~4.36.0 environment and for providing the build, axiom and
mutation logs.

\end{document}